\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=14pt,headsep=9pt]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{RGB}{22,57,85}
\definecolor{sky}{RGB}{120,170,215}
\definecolor{sand}{RGB}{226,160,96}
\definecolor{leaf}{RGB}{120,180,140}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={The probability of a fixed knot in the Petaluma model},
  pdfauthor={Mohan Kolli}]{hyperref}
\usepackage{orcidlink}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Pro}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}
\newcommand{\cG}{\mathcal G}              
\newcommand{\cJ}{\mathcal J}
\newcommand{\cM}{\mathcal M}              
\newcommand{\cN}{\mathcal N}              
\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}
\newcommand{\cS}{\mathcal S}              
\newcommand{\cW}{\mathcal W}              
\newcommand{\kk}{\Bbbk}                   
\newcommand{\col}[1]{\mathsf{#1}}         
\newcommand{\vac}[1]{\langle #1\rangle}   
\newcommand{\St}{\operatorname{St}}       
\newcommand{\nd}{\operatorname{nd}}       
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ev}{\operatorname{ev}}       
\newcommand{\gc}[1]{\{#1\}}
\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\newcommand{\step}[1]{\smallskip\noindent\emph{#1}\ }
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink} The probability of a fixed knot\\[3pt]
in the Petaluma model\par}
\vspace{11pt}
{\large Mohan Kolli\,\orcidlink{0009-0008-0270-2045}}\\[3pt]
{\small\href{mailto:mohan@atemporalresearch.org}{\texttt{mohan@atemporalresearch.org}}}\\[3pt]
{\small 3 January 2027}
\end{center}

\begin{abstract}
Let $K_n$ be the knot of a uniformly random petal diagram with $2n+1$ petals. Even-Zohar, Hass, Linial and Nowik conjectured that
the probability of every fixed knot, the unknot included, decays at least exponentially in $n$, and they proved the bound
$O(n^{-1/10})$. The best earlier bound that we know is $\exp(-c(\log n)^2)$. We prove that there is an absolute constant $c>0$ such that, for all
large $n$, every knot has probability at most $\exp(-cn/(\log n)^2)$. This is the conjectured bound up to the factor $(\log n)^2$ in
the exponent. The same bound already holds for the event that $K_n$ agrees with a given knot on all invariants of finite type of order
at most $C(\log n)^2$, where $C$ is an absolute constant. It follows that, outside an event of comparable probability, $K_n$ has crossing
number at least a constant times $n/(\log n)^2$ and petal number at least a constant times $n/(\log n)^3$. The proof finds many copies
of a long word of nested commutators in the random diagram. With these copies it reduces the leading parts of many finite type
invariants to sums of monomials, one for each copy. A counting argument then bounds the dimension of the quotient of a truncated
polynomial ring by these sums. We also show that this method cannot give a better order than $n/(\log n)^2$ if it uses at most $e^{B\sqrt d}$ invariants of each
order $d$, for a constant $B$. The bounds for a fixed knot and for the invariants of finite type are proved in Lean~4 from one
assumption, Kontsevich's theorem on weight systems.
\end{abstract}

\sect{Results}

A \emph{petal diagram} is a plane curve with $m=2n+1$ straight strands through one point, joined outside by $m$ disjoint petals, none of
which encloses another. The heights of the strands at that point form a permutation, and every knot has such a diagram \cite{adams}. In the
\emph{Petaluma model} of Even-Zohar, Hass, Linial and Nowik \cite{ehln} the permutation is uniformly random. We write $K_n$ for the
resulting random knot, oriented by a fixed direction of the curve. They proved that every value of the Casson invariant has probability at
most $8n^{-1/10}$ \cite[Theorem~5]{petal}, so this also bounds $\Pro(K_n=L)$ for every knot $L$. And they conjectured that the probability
decays at least exponentially in $n$, also for the unknot. The survey \cite[Section~5.4]{survey} conjectures the stronger form
$e^{-\omega(n)}$.

\begin{theorem}\label{main}
There are absolute constants $c>0$ and $n_0$ such that for all $n\ge n_0$
\[
   \sup_L\ \Pro(K_n=L)\ \le\ \exp\Big(-\frac{cn}{(\log n)^2}\Big),
\]
where $L$ runs through all types of oriented knots, the unknot included.
\end{theorem}

The proof uses only invariants of finite type, which are defined in Section~\ref{sec:knots}, and it gives more.

\begin{theorem}\label{types}
There are absolute constants $c>0$, $C$ and $n_0$ such that for all $n\ge n_0$ and every oriented knot $L$, the probability that
$v(K_n)=v(L)$ for all complex valued invariants $v$ of finite type of order at most $C(\log n)^2$ is at most
$\exp(-cn/(\log n)^2)$.
\end{theorem}

Theorem~\ref{types} contains Theorem~\ref{main}, because all invariants agree on $K_n$ and $L$ if $K_n=L$. A knot without an
orientation belongs to at most two types of oriented knots, and together with its mirror image to at most four. So
Theorem~\ref{main} also holds for knots without orientation, and if mirror images are identified, with a smaller $c$.

\begin{corollary}\label{cor}
There are absolute constants $c,c'>0$ such that for all large $n$, with probability at least $1-\exp(-cn/(\log n)^2)$,
\begin{enumerate}
\item[(a)] the crossing number of $K_n$ is at least $c'n/(\log n)^2$, and
\item[(b)] every petal diagram of $K_n$ has at least $c'n/(\log n)^3$ petals.
\end{enumerate}
\end{corollary}

\begin{proof}
Let $p$ be the bound of Theorem~\ref{main}. If a set of types of oriented knots has at most $p^{-1/2}$ members, $K_n$ belongs to
it with probability at most $p^{1/2}$. A knot with $i\ge1$ crossings has a diagram on a rooted connected planar map with $i$
vertices, all of degree four. There are at most $12^i$ such maps, because by Tutte's bijection with all rooted planar maps with $i$
edges their number is $2\cdot3^i(2i)!/(i!\,(i+2)!)$ \cite{tutte}. There are $2^i$ choices of the crossings and two orientations. So at
most $4\cdot24^r$ types of oriented knots have crossing number at most $r$. A petal diagram with $j$ petals is given by a permutation
of its $j$ strands and an orientation. So at most $4r!$ types have a petal diagram with at most $r$ petals. Both numbers are below
$p^{-1/2}$ if $r=c'n/(\log n)^2$, respectively $r=c'n/(\log n)^3$, with $c'$ small.
\end{proof}

The survey \cite{survey} conjectures that the expected crossing number grows faster than $n$.
Corollary~\ref{cor}(a) is weaker than that, but it holds with overwhelming probability.

\medskip\noindent\textbf{Earlier bounds.} After $O(n^{-1/10})$ in \cite{petal}, the best bound we know of is
$\exp(-c(\log n)^2)$, from our paper \cite[Theorem~4]{tours}, which treats several models. In models where a long random curve has many
small local knots, exponential decay for the unknot is classical: see Sumners and Whittington \cite{sw} and Pippenger \cite{pip} for
lattice polygons and Chapman \cite{chapman} for random diagrams. For two models of Chapman a recent preprint shows that every fixed
Alexander polynomial has exponentially small probability \cite{entropy}. These proofs find a linear number of knotted summands. This is
not available here. According to the survey \cite[Section~5.1]{survey}, local entanglements give a trefoil summand in the Petaluma
model only with probability of order $n^{-3}$; we know of no upper bound that covers all ways to get such a summand. In the other
direction, the unknot has probability at least $n^{-n}e^{-O(n)}$. This is stated in \cite{survey}, and it also follows by counting
the diagrams that reduce to one strand by obvious moves \cite[Corollary~5]{count}.

\medskip\noindent\textbf{Idea of the proof.} We sample the heights so that, after everything else is fixed, each strand still has one
fair bit. An invariant of order at most $d$ is then a polynomial of degree at most $2d$ in $m$ bits. Its part of degree $2d$ is given by
a weight system, evaluated on a signed sum over matchings of a random word of letters, with one letter for every strand
(Lemma~\ref{top}). The number of bit strings that give a fixed knot is at most the dimension of the quotient of
$\C[x_1,\dots,x_m]/(x_i^2)$ by these top parts (Lemma~\ref{fibre}).

With high probability the random word contains any given word that is not too long as a subsequence. So we can replace it by a word of our
choice (Lemma~\ref{sample}). We take $g$ copies of a word of nested group commutators of size $N$, in separate variables. We find weight
systems for which the top parts of this word have a simple leading form, a sum of $g$ monomials, one for each copy
(Proposition~\ref{leading}). Modulo such a form a monomial can be moved from one copy to the other copies. A typical monomial of the ring
contains such monomials in almost all copies. Moving all of them gives squares of variables whose square is zero. So typical monomials
vanish in the quotient, and the normalized dimension is at most $e^{-c_1Ng}$ (Proposition~\ref{elimination}). This works for
$g\le e^{c_1N}$, so $N$ is of order $\log n$. A copy costs of order $N^3$ strands. So the exponent is of order $N\cdot n/N^3=n/N^2$.

The weight systems come from differential operators with the commutation relations of the Lie algebras $\mathfrak{gl}_r$. Their
construction is independent of the rest of the proof and fills Section~\ref{sec:weights}.

\medskip\noindent\textbf{Limits.} The constants are explicit, but far from any use. With the choices in Section~\ref{sec:end}, $c$
is about $8\cdot10^{-53}$, and $n_0$ is about $4\cdot10^{57}$. Theorem~\ref{main} is a statement about the order of growth only. In
Section~\ref{limits} we show that the method of the proof cannot give more than $n/(\log n)^2$ in the exponent if it uses at most
$e^{B\sqrt d}$ invariants of each order $d$. All large families of weight systems that we know satisfy such a bound up to products, and products do not
help. Exponential decay stays open.

\medskip\noindent\textbf{What is proved in Lean.} Theorems~\ref{main} and~\ref{types} are proved in Lean~4, for smooth knots in
space, from one assumption: Kontsevich's theorem on weight systems (Theorem~\ref{kontsevich}). Corollary~\ref{cor} and
Section~\ref{limits} are on paper only. Section~\ref{sec:status} gives the details.

\medskip\noindent\textbf{Conventions.} All vector spaces and algebras are over $\C$. Logarithms are natural. In an associative algebra
we write $[U,V]=UV-VU$ and $\ad_UV=[U,V]$, and $\gc{U,V}=UVU^{-1}V^{-1}$ if $U$ and $V$ are invertible. ``Large'' means larger than an
absolute constant. We always write $m=2n+1$. Only in Section~\ref{limits} does the constant depend on a number $B$, and there $m$ is any
positive integer.

\sect{Invariants of finite type}\label{sec:knots}

\textbf{Knots.} An \emph{oriented knot} is a smooth closed curve in $\mathbb R^3$ without self-intersections whose velocity is never
zero. Two knots have the same \emph{type} if a smooth family of knots joins them. A \emph{singular knot} may also pass through finitely
many points twice, with linearly independent velocities of the two strands. We can resolve such a double point into a positive or a
negative crossing. Let $v$ be a complex valued invariant of oriented knots. Its value on a singular knot with $k$ double points is
the sum of its values on the $2^k$ resolutions, with a factor $-1$ for every negative crossing. We say that $v$ has \emph{order at
most $d$} if it vanishes on all singular knots with more than $d$ double points. It is of \emph{finite type} if this holds for some $d$.

\medskip\noindent\textbf{Weight systems.} A \emph{chord word} of degree $d$ is a word of length $2d$ in which each of $d$ labels occurs
exactly twice. It describes $d$ chords of an oriented circle: we go around the circle and write down the label of every endpoint. A
singular knot with $d$ double points also has a chord word: we go around the knot and write down the label of every double point
through which we pass. A \emph{weight system} of degree $d$ is a complex valued function $W$ on the chord words of degree $d$ with the
following properties.
\begin{enumerate}
\item[(1)] The value $W(w)$ does not change if we rename the labels of $w$, or if we move the first letter of $w$ to the end.
\item[(2)] We have the \emph{one-term relation} $W(a\,u\,a\,v)=0$ if every label in the word $u$ occurs twice in $u$. Here the chord $a$
is \emph{isolated}.
\item[(3)] For labels $a\ne b$ and words $P,Q,Q'$ for which the following are chord words we have the \emph{four-term relation}
\[
   W(P\,ba\,Q\,a\,Q')-W(P\,ab\,Q\,a\,Q')+W(P\,a\,Q\,ba\,Q')-W(P\,a\,Q\,ab\,Q')=0 .
\]
\end{enumerate}
In (3) one end of the chord $b$ passes both ends of the chord $a$. The other end of $b$ lies in $P$, $Q$ or $Q'$.

\begin{theorem}[Kontsevich \cite{kon}]\label{kontsevich}
Let $d\ge1$, and let $W$ be a weight system of degree $d$. There is an invariant $v$ of oriented knots of order at most $d$ with the
following property. If a singular knot has $d$ double points and the chord word $w$, then $v$ has the value $W(w)$ on it.
\end{theorem}

See also \cite{bn} and \cite[Theorem~4.2.1]{cdm}. In the proof of Theorems~\ref{main} and~\ref{types} this is the only result about
knots that we use without proof.

\medskip\noindent\textbf{Letters and matchings.} We use seven \emph{colours}, which we call
$\col X,\col W,\col Z,\col G_0,\col G_1,\col M$ and $\col C$. Every colour $\kappa$ has two letters $e_\kappa$ and $f_\kappa$, which we
call \emph{mates}. So there are $14$ letters. Let $\omega$ be the skew form on letters with $\omega(e_\kappa,f_\kappa)=1$,
$\omega(f_\kappa,e_\kappa)=-1$ and $\omega=0$ for all other pairs. Let $\cF$ be the free associative algebra on the $14$ letters. For a
weight system $W$ of degree $d$ let $\widehat W$ be the linear functional on $\cF$ with
\begin{equation}\label{hat}
   \widehat W(l_1l_2\cdots l_{2d})=\sum_MW(M)\prod_{\{i,j\}\in M,\ i<j}\omega(l_i,l_j)
\end{equation}
for all letters $l_1,\dots,l_{2d}$, and with $\widehat W=0$ on all words of other lengths. Here $M$ runs through the perfect matchings
of the positions $1,\dots,2d$, and $W(M)$ is the value of $W$ on the chord word of $M$, in which matched positions have the same label.
Only matchings of mates with mates contribute. If $T$ is a commutative algebra, we extend $\widehat W$ to a $T$-linear map
$\cF\otimes T\to T$.

\medskip\noindent\textbf{Truncated rings and forms.} For a vector $A=(A_1,\dots,A_p)$ of integers $A_i\ge1$ let
\[
   T(A)=\C[x_1,\dots,x_p]/(x_1^{A_1},\dots,x_p^{A_p}).
\]
This algebra has the dimension $A_1\cdots A_p$. For a set $\cP$ of polynomials in $x_1,\dots,x_p$ let $(\cP)$ be the ideal that they
generate in $T(A)$. The \emph{normalized dimension} of the quotient is
\[
   \nd(A;\cP)=\frac{\dim T(A)/(\cP)}{A_1\cdots A_p} .
\]
For a word $\varpi=\varpi_1\cdots\varpi_\ell$ of letters and a weight system $W$ of degree $d$ let
\begin{equation}\label{form}
   \cP_W(\varpi)=\widehat W\big(\exp(z_1\varpi_1)\exp(z_2\varpi_2)\cdots\exp(z_\ell\varpi_\ell)\big)\in\C[z_1,\dots,z_\ell].
\end{equation}
We expand the exponential series. Only the words of length $2d$ contribute. So $\cP_W(\varpi)$ is a homogeneous polynomial of degree
$2d$. We call it the \emph{form} of $W$ at the word $\varpi$.

\sect{From heights to polynomials}\label{sec:bits}

This section turns the probability of a fixed knot into the dimension of a quotient ring. First we describe $K_n$ by a diagram in which
any two strands cross once.

\medskip\noindent\textbf{The petal curve.} For real numbers $a$ and $s$ let $\rho_a(s)=a\,e^{i(n+1)s}+e^{-ins}$. The velocity
of this curve is never zero if $a>n/(n+1)$, because the two terms of $\rho_a'$ have the absolute values $a(n+1)$ and $n$. For $a=1$ we have
$\rho_1(s)=2\cos(ms/2)\,e^{is/2}$. This curve passes through the origin at the $m$ times $s_k=(2k-1)\pi/m$ with $1\le k\le m$, and it
has no other self-intersections. So it is the curve of a petal diagram, see Figure~\ref{fig}. We number the strands at the origin by
$1,\dots,m$ in the order in which the knot visits them. If the strands have different heights $h_1,\dots,h_m$ over the origin, we get a
knot over $\rho_1$. Its type depends only on the order of the heights: if the strands of two knots over $\rho_1$ have the same
order at the origin, we can move the heights of the first knot linearly to those of the second one. The knot $K_n$ is the one with a
uniformly random order of $h_1,\dots,h_m$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[line width=0.9pt,line join=round]
\begin{scope}[scale=1.02]
\draw[ink] plot[domain=0:360,samples=241,variable=\s] ({cos(3*\s)+cos(2*\s)},{sin(3*\s)-sin(2*\s)});
\node[below] at (0,-2.25) {\small $a=1$};
\end{scope}
\begin{scope}[shift={(4.9,0)},scale=1.02]
\draw[ink] plot[domain=0:360,samples=241,variable=\s] ({0.8*cos(3*\s)+cos(2*\s)},{0.8*sin(3*\s)-sin(2*\s)});
\node[below] at (0,-2.25) {\small $a=0.8$};
\end{scope}
\begin{scope}[shift={(8.6,-2.1)},line width=0.7pt]
\fill[sky!35] (0,0) rectangle (1.3,1); \fill[sand!40] (0,1) rectangle (1.3,2);
\fill[sky!35] (0,2) rectangle (1.3,3); \fill[sand!40] (0,3) rectangle (1.3,4);
\draw[ink] (0,0) rectangle (1.3,4); \foreach \y in {1,2,3} \draw[ink] (0,\y)--(1.3,\y);
\node at (0.65,0.5) {$I_1$}; \node at (0.65,1.5) {$I_2$}; \node at (0.65,2.5) {$I_3$}; \node at (0.65,3.5) {$I_4$};
\node[right] at (1.45,0.5) {\small $e_\kappa$, bit $0$}; \node[right] at (1.45,1.5) {\small $f_\kappa$, bit $0$};
\node[right] at (1.45,2.5) {\small $e_\kappa$, bit $1$}; \node[right] at (1.45,3.5) {\small $f_\kappa$, bit $1$};
\end{scope}
\end{tikzpicture}
\caption{Left: the petal curve $\rho_1$ for $n=2$, with $5$ strands through the centre. Middle: the curve $\rho_a$ with $a=0.8$, where
any two strands cross once. Right: the four strips of a colour $\kappa$.}\label{fig}
\end{figure}

\medskip\noindent\textbf{The star diagram.} If $a<1$ is close to $1$, any two strands of $\rho_a$ cross exactly once, close to the centre,
no three strands meet in one point, and $\rho_a$ has no other self-intersections. To see this we look for two times $s=u+w$ and $t=u-w$ that
belong to different points of the circle, so $\sin w\neq0$. Then $\rho_a(s)=\rho_a(t)$ means that
\[
   a\sin((n+1)w)\,e^{imu}=\sin(nw) .
\]
The two sines are not both zero, because $\sin w\ne0$. So $e^{imu}=\pm1$. As $m$ is odd and $(u+\pi,w+\pi)$ gives the same two points as
$(u,w)$, we can assume that $e^{imu}=-1$. This means that $u$ is one of the times $s_k$ up to multiples of $2\pi$, and $w$ is a zero of
$f_a(w)=\sin(nw)+a\sin((n+1)w)$. A trigonometric polynomial of degree $n+1$ has at most $2n+2$ zeros in a period. For $a=1$ we have
$f_1(w)=2\sin(mw/2)\cos(w/2)$, with the $2n+2$ simple zeros $\pi$ and $2\pi j/m$, $|j|\le n$. So for $a$ close to $1$ there is exactly
one zero of $f_a$ near each of these, and no other zero. Near $0$ and $\pi$ the zeros are $0$ and $\pi$ themselves, which we have
excluded. The other zeros are $\pm w_j$ with $w_j$ close to $2\pi j/m$ for $1\le j\le n$. They give the two times $s_k\pm w_j$, which are
close to $s_{k+j}$ and $s_{k-j}$, where we read the indices modulo $m$. Since $m$ is odd, every pair of different strands occurs for
exactly one $k$ and one $j$.

Now suppose that $\rho_a$ has the same value at three times $t_1,t_2,t_3$ that belong to different points of the circle. We have just seen
that $e^{im(t_i+t_j)/2}=\pm1$ for $i\ne j$. So $e^{im(t_i+t_j)}=1$, and the three numbers $e^{imt_i}$ are equal. Since
$\rho_a(t)=e^{-int}(1+a\,e^{imt})$ and $a<1$, the three numbers $e^{-int_i}$ are equal too, and so are the numbers
$e^{it_i}=e^{imt_i}(e^{-int_i})^2$. This is a contradiction. So no three strands meet in one point.

Now take one knot over $\rho_1$ for each order of the heights. We keep the height functions of these finitely many knots and decrease $a$
from $1$ to a value $a_0<1$ that is close to $1$. At each crossing the two times are close to those at which the two strands pass the
centre. So the order of their heights stays the same, and we get smooth families of knots. Hence $K_n$ has the type of the knot over
$\rho_{a_0}$ in which a strand with a larger height is always above a strand with a smaller height. This is the \emph{star diagram} of
\cite{ehln}.

\medskip\noindent\textbf{Signs.} At the centre the strand $k$ of $\rho_1$ has the velocity $\rho_1'(s_k)=(-1)^km\,e^{is_k/2}$. So the
direction turns by $\pi+\pi/m$ from each strand to the next. The directions of any two strands are linearly independent, and the
direction of the strand $j$ arises from that of the strand $i<j$ by a rotation whose sine has the sign $(-1)^{j-i}$. Both facts remain
true for the star diagram. A crossing is positive if the shortest rotation from the direction of the upper strand to the direction of the
lower strand is counterclockwise. So for $i<j$ the crossing of $i$ and $j$ is positive if $i$ is above $j$ and $j-i$ is even, or if $i$ is
below $j$ and $j-i$ is odd.

\medskip\noindent\textbf{Heights.} We sample the order of the heights in a special way. Cut $(0,1)$ into seven equal intervals, one for
each colour, and cut the interval of the colour $\kappa$ into four equal strips $I_1,I_2,I_3,I_4$ from bottom to top. The letter
$e_\kappa$ owns $I_1$ and $I_3$, and the letter $f_\kappa$ owns $I_2$ and $I_4$. For every strand $i$ choose independently a uniform
letter $l_i$, a uniform \emph{offset} $U_i\in(0,1)$ and a fair bit $\beta_i$. If $\beta_i=0$, the height $h_i$ is the point at the
relative height $U_i$ in the lower strip of $l_i$. If $\beta_i=1$, it is the point at the relative height $1-U_i$ in the upper strip of
$l_i$. The heights are independent and uniform on $(0,1)$. So their order is uniformly random, and the knot is $K_n$. The offsets are
pairwise different with probability one, and we assume this from now on.

\begin{lemma}\label{cross}
Given the letters and the offsets, there are independent fair bits $b_i\in\{\beta_i,1-\beta_i\}$ such that the following holds for all
$i<j$. The indicator of a positive crossing of $i$ and $j$ is a polynomial in $b_i$ and $b_j$, of degree at most one in each of them, and
the coefficient of $b_ib_j$ is $\omega(l_i,l_j)$.
\end{lemma}
\begin{proof}
Let $H$ be the indicator of $h_i>h_j$ as a function of $\beta_i$ and $\beta_j$. The coefficient of $\beta_i\beta_j$ in $H$ is
$H(1,1)-H(1,0)-H(0,1)+H(0,0)$. If the colours differ, $H$ is constant, and the coefficient is $0$. If $l_i=l_j$, then $H(1,0)=1$,
$H(0,1)=0$, and $H(1,1)=1-H(0,0)$ because the offsets are different and are reflected in the upper strip. So the coefficient is $0$ again.
If $l_i=e_\kappa$ and $l_j=f_\kappa$, then $H=\beta_i(1-\beta_j)$, and the coefficient is $-1$. If $l_i=f_\kappa$ and $l_j=e_\kappa$, then
$H=1-\beta_j(1-\beta_i)$, and the coefficient is $1$. So it is $-\omega(l_i,l_j)$ in all cases. For the indicator of a positive crossing it
is $-(-1)^{j-i}\omega(l_i,l_j)$.

Let $\sigma_i=(-1)^i$ if $l_i$ is one of the letters $e_\kappa$, and $\sigma_i=-(-1)^i$ if $l_i$ is one of the letters $f_\kappa$. Let
$b_i=\beta_i$ if $\sigma_i=1$, and $b_i=1-\beta_i$ if $\sigma_i=-1$. In the new bits the coefficient is multiplied by
$\sigma_i\sigma_j$. For mates this is $-(-1)^{j-i}$, and we get $\omega(l_i,l_j)$.
\end{proof}

\begin{lemma}\label{top}
Let $W$ be a weight system of degree $d\ge1$, and let $v$ be an invariant as in Theorem~\ref{kontsevich}. Given the letters and the
offsets, $v(K_n)$ is a polynomial of degree at most $2d$ in the bits $b_1,\dots,b_m$, linear in each of them. Its part of degree $2d$,
with the variable $x_i$ in place of $b_i$, is the form $\cP_W(l_1l_2\cdots l_m)$ in the ring $R=\C[x_1,\dots,x_m]/(x_1^2,\dots,x_m^2)$.
\end{lemma}
\begin{proof}
For a moment we consider all choices of the signs at the crossings of the star diagram. Then $v$ is a function of these signs. So it is a
polynomial in the indicators of positive crossings, linear in each of them. The coefficient of the product over a set $S$ of crossings is
the alternating sum of $v$ over the signs at the crossings in $S$, where all other crossings are negative. This is the value of $v$ on a
singular knot with a double point at every crossing in $S$. So the coefficient vanishes for $|S|>d$, and for $|S|=d$ it is the value of
$W$ on the chord word of this singular knot.

Insert the polynomials of Lemma~\ref{cross}, and use that $b_i^2=b_i$. The result has degree at most $2d$. The degree $2d$ arises only from
sets $S$ of $d$ crossings of disjoint pairs of strands, with the product of the coefficients $\omega(l_i,l_j)$ of these pairs. The
knot passes through the double points in the order of the $2d$ strands. So the chord word is that of a perfect matching of these strands.
By \eqref{hat} the part of degree $2d$ is
\[
   \sum_{i_1<\dots<i_{2d}}\widehat W(l_{i_1}l_{i_2}\cdots l_{i_{2d}})\,x_{i_1}x_{i_2}\cdots x_{i_{2d}} .
\]
This is $\cP_W(l_1\cdots l_m)$ in the ring $R$, because there $\exp(x_il_i)=1+x_il_i$.
\end{proof}

\begin{lemma}\label{fibre}
Let $(F_j)$ be a finite or infinite family of functions on $\{0,1\}^m$. Let $F_j$ be a polynomial of degree at most $D_j\ge1$ in the
bits, linear in each of them, and let $P_j\in R$ be its part of degree $D_j$. If all functions $F_j$ are constant on a set
$Y\subset\{0,1\}^m$, then $|Y|\le\dim R/(P_j)$.
\end{lemma}
\begin{proof}
Let $V_k$ be the space of the functions on $Y$ that are polynomials of degree at most $k$ in the bits. Every function on $Y$ lies in
$V_m$. So the graded ring $\bigoplus_kV_k/V_{k-1}$ has the dimension $|Y|$. The classes of the $m$ bits in $V_1/V_0$ generate it, and their
squares vanish because $b_i^2=b_i$. So it is a quotient of $R$. On $Y$ the function $F_j$ is constant, and a constant lies in $V_0$. So
the class of $P_j$ in $V_{D_j}/V_{D_j-1}$ is zero, and the graded ring is a quotient of $R/(P_j)$.
\end{proof}

\begin{proposition}\label{fibres}
Let $D\ge1$, and let $\cW$ be a finite or infinite family of weight systems whose degrees lie between $1$ and $D$. Let $L$ be an oriented
knot, and let $q$ be the probability that $v(K_n)=v(L)$ for all invariants $v$ of order at most $D$. Then
\begin{equation}\label{prob}
   q\ \le\ \frac1{14^m}\sum_l\nd\big((2,\dots,2);\,\cP_W(l),\,W\in\cW\big),
\end{equation}
where $l$ runs through all words of length $m$ in the $14$ letters.
\end{proposition}
\begin{proof}
For every $W\in\cW$ choose an invariant $v_W$ as in Theorem~\ref{kontsevich}. Its order is at most $D$. Fix the letters and the offsets.
Let $Y$ be the set of all values of the bits $b_1,\dots,b_m$ for which $v_W(K_n)=v_W(L)$ for all $W\in\cW$. By Lemmas~\ref{top}
and~\ref{fibre} we have $|Y|\le\dim R/(\cP_W(l),W\in\cW)$ with $l=l_1\cdots l_m$. The bits are independent and fair. So, given the letters
and the offsets, the probability of the event is at most $2^{-m}|Y|$, and this is at most the summand for $l$ in \eqref{prob}. The random
word $l$ is uniform. So the mean over the letters and the offsets gives \eqref{prob}.
\end{proof}

The rest of the proof bounds the right side of \eqref{prob} for a suitable family $\cW$. It is purely algebraic.

\sect{Three ways to compare dimensions}\label{sec:tools}

The inequality \eqref{prob} bounds a probability by normalized dimensions. This section contains three tools that bound such a dimension
from above. The first tool replaces variables by other variables. The second one replaces polynomials by their leading parts. The third one
replaces the random word of the strands by a fixed word.

\medskip\noindent\textbf{Notation.} Let $A=(A_1,\dots,A_p)$ be a vector of integers $A_i\ge1$. Recall that
$T(A)=\C[x_1,\dots,x_p]/(x_1^{A_1},\dots,x_p^{A_p})$ and that $\nd(A;\cP)$ is the dimension of $T(A)/(\cP)$ divided by $A_1\cdots A_p$. So
we have $0\le\nd(A;\cP)\le1$. We call $A_i$ the \emph{truncation} of the variable $x_i$. A variable with truncation $1$ is zero in $T(A)$,
and we may leave it out. The set $\cP$ may be infinite. Its elements matter only modulo the powers $x_i^{A_i}$, so they may also be elements
of $T(A)$. If $\cP$ consists of polynomials $P_j$ with $j$ in an index set $\cJ$, we write $\nd(A;P_j,\,j\in\cJ)$.

Let $I$ be an ideal in a commutative $\C$-algebra $R$ such that $R/I$ has finite dimension, and let $f,f'\in R$. Then
\begin{equation}\label{tools:product}
   \dim R/(I+(ff'))\ \le\ \dim R/(I+(f))+\dim R/(I+(f')),
\end{equation}
because multiplication by $f$ maps $R/(I+(f'))$ onto the kernel of the projection from $R/(I+(ff'))$ to $R/(I+(f))$. The power $x_i^{A_i}$
is zero in $T(A)$. So we can apply \eqref{tools:product} to its $A_i$ factors $x_i$, and we get
\begin{equation}\label{tools:zero}
   \nd(A;\cP)\ \le\ \nd(A';\cP),
\end{equation}
where $A'$ arises from $A$ if we replace the entry $A_i$ by $1$. In words, the normalized dimension does not decrease if we set a variable
to zero.

\begin{lemma}[Semicontinuity]\label{semi}
For every $j\in\cJ$ let $P_j(\mu)$ be a polynomial in $x_1,\dots,x_p$ and in a parameter $\mu$. Let $\mu_0\in\C$. Then
$\nd(A;P_j(\mu),\,j\in\cJ)\le\nd(A;P_j(\mu_0),\,j\in\cJ)$ for all but finitely many $\mu\in\C$.
\end{lemma}
\begin{proof}
The ideal that the $P_j(\mu)$ generate in $T(A)$ is the linear span of the products $qP_j(\mu)$ with $q\in T(A)$. Let $k$ be its dimension
for $\mu=\mu_0$. Choose $k$ of these products whose values at $\mu_0$ are linearly independent. Take a linear map $T(A)\to\C^k$ that sends
these values to the standard basis. It sends the $k$ products to vectors whose determinant is a polynomial in $\mu$ with the value $1$ at
$\mu_0$. So the determinant vanishes only for finitely many $\mu$. For all other $\mu$ the $k$ products are linearly independent, and the
ideal has at least the dimension $k$.
\end{proof}

\begin{lemma}[Substitution]\label{subst}
Let $A=(A_1,\dots,A_p)$ and $B=(B_1,\dots,B_q)$ be vectors of truncations, and let $r:\{1,\dots,p\}\to\{1,\dots,q\}$ be a map with
$A_s=B_{r(s)}$ for all $s$. Let $\mu_1,\dots,\mu_p\in\C$, and let $\phi:\C[z_1,\dots,z_p]\to\C[y_1,\dots,y_q]$ be the homomorphism of
algebras with $\phi(z_s)=\mu_sy_{r(s)}$. Then $\nd(A;\cP)\le\nd(B;\phi(\cP))$ for every set $\cP\subset\C[z_1,\dots,z_p]$.
\end{lemma}
\begin{proof}
\emph{One variable.} Let $x$ and $y$ be two variables of a truncated ring with the same truncation $h$, let $\cP$ be a set of polynomials,
and let $\mu\in\C$. For $\nu\in\C$ let $Q_\nu$ be the quotient ring that we get if we substitute $\nu y$ for $x$ in all elements of $\cP$
and leave out the variable $x$. We claim that the quotient of the original ring by $\cP$ has at most the dimension $h\dim Q_\mu$. In the
original ring we have for every $\nu$
\[
   0=x^h-(\nu y)^h=\prod_{\zeta^h=1}(x-\zeta\nu y).
\]
By \eqref{tools:product} the dimension in question is at most the sum of the $h$ numbers $\dim Q_{\zeta\nu}$. By Lemma~\ref{semi} we have
$\dim Q_{\nu'}\le\dim Q_\mu$ for all but finitely many $\nu'$. So we can choose $\nu$ such that this holds for all $h$ numbers
$\nu'=\zeta\nu$. This proves the claim.

\emph{All variables.} Take the truncated ring in the variables $z_1,\dots,z_p,y_1,\dots,y_q$ with the truncations $A$ and $B$. The elements
of $\cP$ do not contain the variables $y_i$. So the quotient by $\cP$ has the dimension $B_1\cdots B_q\cdot\dim T(A)/(\cP)$. Substitute
$\mu_sy_{r(s)}$ for $z_s$, one variable after the other. By the claim the dimension above is at most $A_1\cdots A_p\cdot\dim
T(B)/(\phi(\cP))$. Divide by all truncations.
\end{proof}

We call the positions of a word its \emph{slots}. For the forms of a word $\varpi=\varpi_1\cdots\varpi_p$ the lemma says the following. We
may replace the variable of each slot by a constant times another variable with the same truncation, and several slots may receive the same
variable. The new forms
are
\begin{equation}\label{tools:word}
   \phi(\cP_W(\varpi))=\widehat W\big(\exp(\mu_1y_{r(1)}\varpi_1)\cdots\exp(\mu_py_{r(p)}\varpi_p)\big).
\end{equation}

\begin{lemma}[Leading parts]\label{lead}
Give every variable $x_i$ a weight in $\Z$, and let the weight of a monomial be the sum of the weights of its factors. For every $j\in\cJ$
let $c_j\in\Z$, let $P_j\in T(A)$ be a combination of monomials of weight at most $c_j$, and let $P_j^\circ$ be the part of $P_j$ of weight
$c_j$. Then $\nd(A;P_j,\,j\in\cJ)\le\nd(A;P_j^\circ,\,j\in\cJ)$.
\end{lemma}
\begin{proof}
Let $P_{j,w}$ be the part of $P_j$ of weight $w$, and put $Q_j(t)=\sum_{w\le c_j}t^{c_j-w}P_{j,w}$ for $t\in\C$. This is a polynomial in $t$
with $Q_j(0)=P_j^\circ$. Let $w_i$ be the weight of $x_i$. For $t\ne0$ the automorphism $x_i\mapsto t^{w_i}x_i$ of $T(A)$ sends $Q_j(t)$ to
$t^{c_j}P_j$. So $\nd(A;Q_j(t),\,j\in\cJ)=\nd(A;P_j,\,j\in\cJ)$ for all $t\ne0$. Lemma~\ref{semi} with $\mu_0=0$ gives the claim.
\end{proof}

We call the step from the $P_j$ to the $P_j^\circ$ a \emph{selection}. We may make several selections one after the other, each with its own
weights. If we change the signs of all weights, we see that we may also keep the parts of smallest weight.

\medskip\noindent\textbf{Sampling.} The third tool bounds the right side of \eqref{prob}. It rests on the equation
\[
   \exp(xl)\exp(x'l)=\exp((x+x')l)
\]
for a letter $l$. Strands with the same letter act together like one slot with a larger truncation if we
set the variables of all strands between them to zero.

\begin{lemma}[Sampling]\label{sample}
Let $\varpi=\varpi_1\cdots\varpi_\ell$ be a word in the $14$ letters, let $H\ge2$ be an integer, and let $A=(A_1,\dots,A_\ell)$ be a vector
of truncations with $2\le A_s\le H$ for all $s$. Let $\cW$ be a finite or infinite family of weight systems, and let
$\lambda=1-\frac1{14}\big(1-\cos\frac\pi{2H}\big)$. Then
\begin{equation}\label{tools:sampling}
   \frac1{14^m}\sum_{l}\nd\big((2,\dots,2);\cP_W(l),\,W\in\cW\big)\ \le\ \nd\big(A;\cP_W(\varpi),\,W\in\cW\big)
   +\lambda^m\Big(\frac\pi2\Big)^\ell,
\end{equation}
where $l$ runs through all words of length $m$ in the $14$ letters.
\end{lemma}
\begin{proof}
We read the strands one after the other, and we fill the slots of $\varpi$ one after the other. A strand goes into the slot that we are
filling if it has the letter of this slot. We drop all other strands.

\emph{States.} A \emph{state} is a vector $\tau$ of truncations for the slots. Either $\tau=A$, or $\tau=(A_1,\dots,A_{c-1},h,1,\dots,1)$
with $1\le c\le\ell$ and $1\le h<A_c$. In the second case the slots before $c$ are full, the slot $c$ is \emph{open}, and the slots behind
$c$ are absent. For a state $\tau$ and a word $l=l_1\cdots l_k$ let
\[
   D(\tau;l)=\nd\big((\tau_1,\dots,\tau_\ell,2,\dots,2);\cP_W(\varpi l),\,W\in\cW\big),
\]
where $\varpi l$ is the word $\varpi_1\cdots\varpi_\ell l_1\cdots l_k$. We denote its variables by $z_1,\dots,z_\ell,x_1,\dots,x_k$. The
variables $x_1,\dots,x_k$ have truncation $2$. They belong to the strands that we have not read yet. Let $D_k(\tau)$ be the mean of
$D(\tau;l)$ over all words $l$ of length $k$. As we may leave out variables with truncation $1$, the left side of \eqref{tools:sampling} is
$D_m(1,\dots,1)$. The first term on the right side is $D_0(A)$, and we call it $\rho$.

\emph{One strand.} Let $l=l_1l'$ be a word of positive length. By \eqref{tools:zero} we may set $x_1$ to zero, and we get
\begin{equation}\label{tools:drop}
   D(\tau;l_1l')\ \le\ D(\tau;l').
\end{equation}
We can do better if $\tau$ has an open slot $c$ and $l_1=\varpi_c$. Let $h=\tau_c$, and let $\tau^+$ and $\tau^-$ be the vectors that arise
from $\tau$ if we replace the entry $h$ by $h+1$ and by $h-1$. We claim that
\begin{equation}\label{tools:split}
   2h\,D(\tau;\varpi_cl')\ \le\ (h+1)\,D(\tau^+;l')+(h-1)\,D(\tau^-;l'),
\end{equation}
where we read the last term as zero if $h=1$. The slots behind $c$ are absent. So $\exp(z_c\varpi_c)$ and $\exp(x_1\varpi_c)$ are
neighbours, and their product is $\exp(u\varpi_c)$ with $u=z_c+x_1$. Hence the forms are polynomials in $u$ and in the variables other than
$z_c$ and $x_1$. Let $Q$ be the quotient ring whose dimension defines $D(\tau;\varpi_cl')$, and let $Q'\subset Q$ be the subring that $u$
and these other variables generate. As $z_c=u-x_1$ and $x_1^2=0$, we have $Q=Q'+x_1Q'$. From $x_1^2=0$ and $z_c^h=0$ we get
\[
   u^{h+1}=(z_c+x_1)^{h+1}=0,\qquad 0=(u-x_1)^h=u^h-h\,u^{h-1}x_1.
\]
By the first equation $Q'$ is a quotient of the ring for $D(\tau^+;l')$, with $u$ as the variable of the slot $c$. By the second equation
$x_1u^{h-1}$ lies in $Q'$. So the linear map $q\mapsto x_1q$ from $Q'$ onto the quotient vector space $Q/Q'$ vanishes on the multiples of
$u^{h-1}$, and $Q/Q'$ is, as a vector space, a quotient of the ring for $D(\tau^-;l')$. It is zero if $h=1$. Hence $\dim Q$ is at most the sum of the dimensions of these two rings. We
divide by the truncations of the variables other than $z_c$ and $x_1$ and get \eqref{tools:split}.

\emph{An eigenfunction.} Let $\theta=\pi/(2H)$ and $\psi(h)=\sin(\theta h)/h$ for $1\le h\le H$. The addition theorem of the sine gives
\begin{equation}\label{tools:eigen}
   (h+1)\psi(h+1)+(h-1)\psi(h-1)=2h\cos\theta\,\psi(h)\qquad(1\le h<H),
\end{equation}
where again the second term is zero if $h=1$. The sine is concave on $[0,\pi/2]$ and vanishes at $0$. So $\psi$ is positive and decreasing,
and $2\theta/\pi\le \psi(h)\le\theta$. For a state $\tau$ let
\[
   \Phi(\tau)=\prod_{s=1}^\ell\frac{\psi(\tau_s)}{\psi(A_s)} .
\]
It follows that $\Phi(\tau)\ge1$ for every state $\tau$ and that $\Phi(1,\dots,1)\le(\pi/2)^\ell$. If $\tau$ has the open slot $c$ and
$h=\tau_c$, then \eqref{tools:eigen} remains true with $\Phi(\tau^+)$, $\Phi(\tau^-)$ and $\Phi(\tau)$ in place of $\psi(h+1)$, $\psi(h-1)$
and $\psi(h)$.

\emph{Induction on the number of strands.} We show that
\begin{equation}\label{tools:induction}
   D_k(\tau)\ \le\ \rho+\lambda^k\,\Phi(\tau)\qquad\text{for all states $\tau$ and all $k\ge0$.}
\end{equation}
For $k=0$ this holds because $D_0(\tau)\le1\le\Phi(\tau)$. Suppose that it holds for $k$. If $\tau=A$, we drop all strands by
\eqref{tools:drop} and get $D_{k+1}(A)\le D_0(A)=\rho$. Otherwise let $c$ be the open slot and $h=\tau_c$. We use \eqref{tools:split} if the
first strand has the letter $\varpi_c$, and \eqref{tools:drop} if it has one of the $13$ other letters. The vector $\tau^+$ is a state, and
so is $\tau^-$ if $h\ge2$. So the induction hypothesis and \eqref{tools:eigen} for $\Phi$ give
\[
\begin{split}
   D_{k+1}(\tau)\ &\le\ \frac{13}{14}D_k(\tau)+\frac1{14}\cdot\frac{(h+1)D_k(\tau^+)+(h-1)D_k(\tau^-)}{2h}\\
   &\le\ \rho+\lambda^k\Big(\frac{13}{14}+\frac{\cos\theta}{14}\Big)\Phi(\tau)\ =\ \rho+\lambda^{k+1}\Phi(\tau).
\end{split}
\]
This proves \eqref{tools:induction}. For $k=m$ and $\tau=(1,\dots,1)$ it gives \eqref{tools:sampling}.
\end{proof}

\sect{The words and their leading parts}\label{sec:words}

We construct a word for every size $N\ge1$ and every number $g\ge1$ of copies. We also attach a weight system $W_r$ to every row $r$. The
rows are a finite index set that we define below. The word is long, but the leading parts of its forms are short: they are sums of $g$
monomials, one for each copy. Throughout, $i$, $a$ and $a'$ denote indices from $0$ to $N-1$, and $\delta$ denotes a copy, $1\le\delta\le
g$.

\medskip\noindent\textbf{Anchors.} The word consists of group commutators $\gc{U,V}=UVU^{-1}V^{-1}$. We evaluate them in the algebra
$\cF\otimes T$, where $T$ is a truncated ring. Let $\varepsilon,\varepsilon'\in T$ satisfy $\varepsilon^2=\varepsilon'^2=0$, and let
$U,V,Z\in\cF\otimes T$. Then $(1+\varepsilon U)^{-1}=1-\varepsilon U$ and
\begin{equation}\label{words:gc}
   \gc{1+\varepsilon U,\,1+\varepsilon'V}=1+\varepsilon\varepsilon'[U,V],\qquad
   (1+\varepsilon U)\,Z\,(1+\varepsilon U)^{-1}=Z+[\varepsilon U,Z],
\end{equation}
because the linear terms of the commutator cancel and every other term contains $\varepsilon^2$ or $\varepsilon'^2$. The commutator has the
form $1+\varepsilon''U''$ again. Here $\varepsilon''=\varepsilon\varepsilon'$ has square zero, and $U''$ is the bracket. So we can nest such
commutators, and no error terms arise. This is why most variables of the word have truncation $2$. We call them \emph{anchors}. For an
anchor $\varepsilon$ and a letter $l$ we have $\exp(\varepsilon l)=1+\varepsilon l$. A few other variables have a larger truncation. If
$y\in T$ is nilpotent and $l$ is a letter, then
\begin{equation}\label{words:conj}
   \exp(yl)\,U\exp(-yl)=\sum_{p\ge0}\frac{y^p}{p!}\,\ad_l^p\,U .
\end{equation}

\medskip\noindent\textbf{Three families of brackets.} The leading parts of the word consist of brackets of three kinds. For $\chi,p,q\ge0$
we define the following elements of $\cF$:
\begin{equation}\label{words:brackets}
\begin{split}
   A(\chi;p,q)&=\big[\ad_{f_{\col C}}^p\ad_{e_{\col C}}^q\big[[e_{\col G_1},\ad_{e_{\col X}}^\chi e_{\col W}],e_{\col C}\big],\,
             [f_{\col C},e_{\col Z}]\big],\\
   R(p,q)&=\big[\ad_{f_{\col M}}^p\ad_{e_{\col M}}^q[f_{\col G_1},e_{\col M}],\,[f_{\col M},[f_{\col W},f_{\col Z}]]\big],\\
   B(p,q)&=\big[\ad_{f_{\col M}}^p\ad_{e_{\col M}}^q[f_{\col G_0},e_{\col M}],\,[f_{\col M},[f_{\col X},e_{\col G_1}]]\big]
          +\big[\ad_{f_{\col M}}^p\ad_{e_{\col M}}^q[f_{\col G_1},e_{\col M}],\,[f_{\col M},[f_{\col X},e_{\col G_0}]]\big].
\end{split}
\end{equation}
The two terms of $B(p,q)$ differ by the exchange of $\col G_0$ and $\col G_1$. The colours have different tasks. The letters of $\col C$ and
$\col M$ make the exponents $p$ and $q$ visible. The letters of $\col X$ count the blocks. The letters of $\col G_0$ and $\col G_1$ link the
brackets to a chain, and those of $\col W$ and $\col Z$ join its two ends.

\medskip\noindent\textbf{Parts.} A copy has $3N$ \emph{parts}: for every index one \emph{closing part}, one \emph{end part} and one
\emph{block}. Every part has its own variables. These are five anchors $\varepsilon_1,\dots,\varepsilon_5$ and two variables $y',y''$ with
truncation $20N$. A closing part has one more variable $\xi$ with truncation $20N$. Let $T$ be the truncated ring in the $22Ng$ variables of
all parts of all copies. For a set $\cP\subset T$ let $\nd(\cP)$ be the normalized dimension with respect to this ring, so we omit the
truncations. For a given part we write $\varepsilon=\varepsilon_1\varepsilon_2\varepsilon_3\varepsilon_4\varepsilon_5$. Then
$\varepsilon^2=0$.

For letters $l,l',l''$ and the variables of a part let
\[
\begin{split}
   \mathcal L(l,l',l'')&=\gc{\,\mathcal H\gc{\exp(\varepsilon_1l),\exp(\varepsilon_2e_{\col M})}\mathcal H^{-1},\
   \gc{\exp(\varepsilon_3f_{\col M}),\gc{\exp(\varepsilon_4l'),\exp(\varepsilon_5l'')}}\,},\\
   \mathcal H&=\exp(y'f_{\col M})\exp(y''e_{\col M}).
\end{split}
\]
The end part with the index $a'$ in the copy $\delta$ is $\cR_{\delta,a'}=\mathcal L(f_{\col G_1},f_{\col W},f_{\col Z})$. The block with
the index $i$ is the product $\cB_{\delta,i}=\mathcal L(f_{\col G_0},f_{\col X},e_{\col G_1})\,\mathcal L(f_{\col G_1},f_{\col X},e_{\col
G_0})$, in which both factors have the same seven variables. The closing part with the index $a$ is
\[
\begin{split}
   \cA_{\delta,a}&=\gc{\,\mathcal Q\gc{\gc{\exp(\varepsilon_1e_{\col G_1}),\mathcal V},\exp(\varepsilon_3e_{\col C})}\mathcal Q^{-1},\
   \gc{\exp(\varepsilon_4f_{\col C}),\exp(\varepsilon_5e_{\col Z})}\,},\\
   \mathcal V&=\exp(\xi e_{\col X})\exp(\varepsilon_2e_{\col W})\exp(-\xi e_{\col X}),\qquad
   \mathcal Q=\exp(y'f_{\col C})\exp(y''e_{\col C}).
\end{split}
\]
By \eqref{words:gc} and \eqref{words:conj} these elements of $\cF\otimes T$ are
\begin{equation}\label{words:values}
   \cA_{\delta,a}=1+\varepsilon\mathbf A_{\delta,a},\qquad \cR_{\delta,a'}=1+\varepsilon\mathbf R_{\delta,a'},\qquad
   \cB_{\delta,i}=1+\varepsilon\mathbf B_{\delta,i},
\end{equation}
where $\varepsilon$ always belongs to the part in question and, with the variables of this part,
\begin{equation}\label{words:series}
   \mathbf A_{\delta,a}=\sum_{\chi,p,q}\frac{\xi^\chi y'^py''^q}{\chi!\,p!\,q!}A(\chi;p,q),\quad
   \mathbf R_{\delta,a'}=\sum_{p,q}\frac{y'^py''^q}{p!\,q!}R(p,q),\quad
   \mathbf B_{\delta,i}=\sum_{p,q}\frac{y'^py''^q}{p!\,q!}B(p,q).
\end{equation}
All exponents run from $0$ to $20N-1$. For the block we used that $(1+\varepsilon U)(1+\varepsilon V)=1+\varepsilon(U+V)$.

\medskip\noindent\textbf{The word.} Consider the product
\begin{equation}\label{words:word}
   \prod_{\delta=1}^g\gc{\,\cA_\delta,\ \mathcal U_\delta\,\cR_\delta\,\mathcal U_\delta^{-1}\,},\qquad
   \cA_\delta=\prod_a\cA_{\delta,a},\quad \cR_\delta=\prod_{a'}\cR_{\delta,a'},\quad \mathcal U_\delta=\prod_i\cB_{\delta,i},
\end{equation}
with all factors in increasing order of their indices. Write out all commutators and inverses. The result has the form
$\exp(\mu_1x_1\varpi_1)\cdots\exp(\mu_\ell x_\ell\varpi_\ell)$. Here $\varpi_s$ is a letter, $\mu_s$ is $1$ or $-1$, and $x_s$ is one of the
variables of the parts. The same variable occurs for several $s$. This defines our word $\varpi=\varpi_1\cdots\varpi_\ell$. The slot $s$
gets the truncation $A_s\in\{2,20N\}$ of the variable $x_s$. A closing part consists of $52$ exponentials, an end part of $36$ and a block
of $72$. So the length of the word is
\begin{equation}\label{words:length}
   \ell=2\,(52N+2\cdot72N+36N)\,g=464\,Ng .
\end{equation}

\medskip\noindent\textbf{Rows and their weight systems.} Let $W$ be a weight system, and let $\chi,v\ge0$ and
$p_0,q_0,\dots,p_v,q_v,p',q'\ge0$ be integers. We define
\begin{multline*}
   \Theta_W\big(\chi;(p_0,q_0);(p_1,q_1),\dots,(p_v,q_v);(p',q')\big)\\
   =\widehat W\Big(\big[A(\chi;p_0,q_0),\ \ad_{B(p_1,q_1)}\cdots\ad_{B(p_v,q_v)}R(p',q')\big]\Big).
\end{multline*}
The next proposition provides the weight systems. We prove it in Section~\ref{sec:weights}.

\begin{proposition}\label{weights}
Let $t\ge0$ be even, let $J_1,\dots,J_t,J'\ge0$ be integers such that $J'+\sum_iJ_i$ is even, and let $b$ be an integer that is at least $3$
plus every one of the numbers $J_1,\dots,J_t,J'$. There is a weight system $W$ of degree $d=2b+3+3t+J'+\sum_iJ_i$ with the following
properties for all integers $\chi,v\ge0$ and $p_0,q_0,\dots,p_v,q_v,p',q'\ge0$, where
$\Theta=\Theta_W(\chi;(p_0,q_0);(p_1,q_1),\dots,(p_v,q_v);(p',q'))$.
\begin{enumerate}
\item[(a)] If $v>t$, then $\Theta=0$.
\item[(b)] If $v=t$ and $\Theta\neq0$, then $\chi=t$, $p'=q'$ and $p_i=q_i$ for $0\le i\le t$, and $p_0\le2b-2$. If moreover $p_0=2b-2$,
then $p_1,\dots,p_t,p'$ are the numbers $J_1,\dots,J_t,J'$ in some order.
\item[(c)] $\Theta_W\big(t;(2b-2,2b-2);(J_1,J_1),\dots,(J_t,J_t);(J',J')\big)\neq0$.
\end{enumerate}
\end{proposition}

A \emph{row} is a triple $r=(S,a,a')$ of a set $S\subset\{0,\dots,N-1\}$ with an even number $t=|S|$ of elements and of two indices $a$ and
$a'$. The set $S$ may be empty. Let $\mathfrak R$ be the set of all rows. We attach the numbers
\begin{equation}\label{words:numbers}
   J(i)=2i,\qquad J'(a')=2N+2a',\qquad b(a)=4N+1+a
\end{equation}
to the block $i$, to the end part $a'$ and to the closing part $a$. We call $J(i)$ the \emph{assigned exponent} of the block $i$, $J'(a')$
that of the end part $a'$, and $2b(a)-2$ that of the closing part $a$. The numbers $J(i)$ and $J'(a')$ are all even and pairwise different,
and $b(a)$ is at least $3$ plus every one of them. So we can apply Proposition~\ref{weights} to the $t$ numbers $J(i)$ with $i\in S$, in
increasing order, in the place of $J_1,\dots,J_t$, to $J'=J'(a')$ and to $b=b(a)$. Let $W_r$ be the weight system that we get, and let $d_r$
be its degree. Then
\begin{equation}\label{words:degree}
   1\ \le\ d_r=2b(a)+3+3t+J'(a')+\sum_{i\in S}J(i)\ \le\ 20N^2 .
\end{equation}

\medskip\noindent\textbf{The leading forms.} For a copy $\delta$ we define the monomials
\begin{equation}\label{words:monomials}
   E_{\delta,a,t}=\varepsilon\,\xi^t(y'y'')^{2b(a)-2},\qquad E'_{\delta,a'}=\varepsilon\,(y'y'')^{J'(a')},\qquad
   M_{\delta,i}=\varepsilon\,(y'y'')^{J(i)}
\end{equation}
in the variables of the closing part $a$, of the end part $a'$ and of the block $i$ of this copy. So every part appears with its assigned
exponent. The \emph{leading form} of the row $r=(S,a,a')$ is
\begin{equation}\label{words:form}
   F_r=\sum_{\delta=1}^gF_{r,\delta},\qquad F_{r,\delta}=E_{\delta,a,t}\,E'_{\delta,a'}\prod_{i\in S}M_{\delta,i},\qquad t=|S| .
\end{equation}

\begin{proposition}\label{leading}
For all $N\ge1$ and $g\ge1$ the word $\varpi$ of length $464Ng$, its truncations $A=(A_1,\dots,A_\ell)$ and the weight systems $W_r$ satisfy
\[
   \nd\big(A;\cP_{W_r}(\varpi),\,r\in\mathfrak R\big)\ \le\ \nd\big(F_r,\,r\in\mathfrak R\big).
\]
\end{proposition}
\begin{proof}
We first return from the slots to the variables of the parts. Then we make four selections. The first one leaves one closing part and one
end part. The second one fixes the number of blocks. The third one fixes the exponents in the closing part. The last one leaves only parts
with their assigned exponents.

\step{Step 1: the variables of the parts.} Let $P_r\in T$ be the value of $\widehat W_r$ at the product \eqref{words:word}. By
Lemma~\ref{subst} and \eqref{tools:word} the left side is at most $\nd(P_r,\,r\in\mathfrak R)$.

\step{Step 2: one closing part and one end part.} Give the anchor $\varepsilon_1$ of every closing part and of every end part the weight
$1$, and all other variables the weight $0$. For elements of $\cF\otimes T$ the weight refers to the coefficients in $T$. For a copy
$\delta$ let
\[
   X_\delta=\sum_a\varepsilon\mathbf A_{\delta,a},\qquad
   Y_\delta=\mathcal U_\delta\Big(\sum_{a'}\varepsilon\mathbf R_{\delta,a'}\Big)\mathcal U_\delta^{-1}.
\]
Both elements have weight $1$. Up to terms of weight at least $2$, the two entries of the commutator in \eqref{words:word} are $1+X_\delta$
and $1+Y_\delta$. Since $\gc{U,V}=1+(UV-VU)U^{-1}V^{-1}$, the commutator is $1+[X_\delta,Y_\delta]$ up to terms of weight at least $3$. So
the whole product is $1+\sum_\delta[X_\delta,Y_\delta]$ up to terms of weight at least $3$. We have $\widehat W_r(1)=0$, because $d_r>0$.
Hence $P_r$ has no part of weight less than $2$, and its part of weight $2$ is
\[
   P'_r=\sum_{\delta=1}^g\widehat W_r\big([X_\delta,Y_\delta]\big).
\]
By Lemma~\ref{lead}, used for the smallest weight, $\nd(P_r,\,r\in\mathfrak R)\le\nd(P'_r,\,r\in\mathfrak R)$.

\step{Step 3: expansion into monomials.} By \eqref{words:gc} the conjugation with a block $\cB_{\delta,i}$ sends $Z$ to
$Z+[\varepsilon\mathbf B_{\delta,i},Z]$. So $Y_\delta$ is the sum of the elements
\[
   \ad_{\varepsilon\mathbf B_{\delta,i_1}}\cdots\ad_{\varepsilon\mathbf B_{\delta,i_v}}\big(\varepsilon\mathbf R_{\delta,\alpha'}\big)
\]
over all indices $\alpha'$ and all sets $S'=\{i_1<\dots<i_v\}$ of indices. We insert \eqref{words:series}. Then $P'_r$ becomes a sum over
the copies $\delta$ and over the \emph{configurations} $\Gamma$. A configuration has three ingredients. The first one is a closing part
$\alpha$ with exponents $\chi,p_0,q_0$ of its variables $\xi,y',y''$. The second one is a set $S'=\{i_1<\dots<i_v\}$ of blocks with
exponents $p_k,q_k$ of the variables $y',y''$ of the block $i_k$ for $1\le k\le v$. The third one is an end part $\alpha'$ with exponents
$p',q'$ of its variables $y',y''$. Let $x_\delta^\Gamma$ be the product of these powers and of all anchors of the parts of $\Gamma$, in the
variables of the copy $\delta$. The summand for $\delta$ and $\Gamma$ is
\begin{equation}\label{words:summand}
   \beta_\Gamma\,\Theta_{W_r}\big(\chi;(p_0,q_0);(p_1,q_1),\dots,(p_v,q_v);(p',q')\big)\,x_\delta^\Gamma,
\end{equation}
where $\beta_\Gamma>0$ is the inverse of the product of the factorials of all exponents of $\Gamma$.

\step{Step 4: the number of blocks and the closing part.} We describe the next selections for a row $r=(S,a,a')$ with $t=|S|$. The weights
do not depend on $r$, so Lemma~\ref{lead} applies to all rows at once. Only the configurations with a nonzero coefficient in
\eqref{words:summand} count, and for them we use Proposition~\ref{weights}. Give the anchor $\varepsilon_1$ of every block the weight $1$,
and all other variables the weight $0$. Then $x_\delta^\Gamma$ has the weight $v$, and (a) says that $v\le t$. By Lemma~\ref{lead} we may
keep only the configurations with $v=t$. By (b) these satisfy $\chi=t$, the two exponents of $y'$ and $y''$ agree in every part, and
$p_0\le2b(a)-2$. Now give the variables $y',y''$ of every closing part the weight $1$, and all other variables the weight $0$. Then
$x_\delta^\Gamma$ has the weight $p_0+q_0=2p_0$. By Lemma~\ref{lead} we may keep only the configurations with $p_0=2b(a)-2$. By (b) the
exponents $p_1,\dots,p_t$ and $p'$ are now the numbers $J(i)$ with $i\in S$ and $J'(a')$ in some order.

\step{Step 5: the assigned exponents.} In the last selection we use a convex function. Let $J$ be the assigned exponent of a part. Give the
variables $y'$ and $y''$ of this part the weight $J$, and give its anchor $\varepsilon_1$ the weight $-J^2$. Do this for all parts. All
other variables get the weight $0$. If a part occurs in a configuration with the exponents $p=q$, it contributes
\[
   2pJ-J^2=p^2-(p-J)^2\ \le\ p^2
\]
to the weight, with equality only for $p=J$. So the weight of $x_\delta^\Gamma$ is at most the sum of the squares of the exponents
$p_0,p_1,\dots,p_t$ and $p'$. For all configurations that are left, this sum has the same value
\[
   (2b(a)-2)^2+J'(a')^2+\sum_{i\in S}J(i)^2 .
\]
By Lemma~\ref{lead} we may keep only the configurations that attain it. In these every part has its assigned exponent. For the closing part
this means $2b(\alpha)-2=2b(a)-2$, so $\alpha=a$. For the other parts it means that the numbers $J(i)$ with $i\in S'$ and $J'(\alpha')$ are
the numbers $J(i)$ with $i\in S$ and $J'(a')$ in some order. Different blocks and end parts have different numbers. So $S'=S$ and
$\alpha'=a'$.

For every copy $\delta$ one configuration is left. Its monomial is $F_{r,\delta}$. Its coefficient $\beta_r$ does not depend on $\delta$,
and by (c) it is not zero. So the last selection leaves the forms $\beta_rF_r$. They generate the same ideal as the forms $F_r$.
\end{proof}

\sect{Elimination}\label{sec:elim}

We now show that the leading forms leave only an exponentially small part of the truncated ring. We keep the notation of
Section~\ref{sec:words}. In particular $T$ is the truncated ring in the variables of all parts of all copies, and $\nd(\cP)$ is the
normalized dimension with respect to $T$.

\begin{proposition}\label{elimination}
There are constants $c_1>0$ and $N_1$ such that
\[
   \nd\big(F_r,\,r\in\mathfrak R\big)\ \le\ \exp(-c_1Ng)
\]
for all $N\ge N_1$ and all integers $g$ with $2\le g\le\exp(c_1N)$.
\end{proposition}

The idea of the proof is the following. Modulo the forms $F_r$ we can move a monomial $F_{r,\delta}$ from the copy $\delta$ to the other
copies. A typical monomial of $T$ contains such monomials in almost every copy. If we move all of them, we get squares of anchors, and these
are zero.

\medskip\noindent\textbf{Random monomials.} A monomial is \emph{reduced} if all its exponents are smaller than the truncations of the
variables. The reduced monomials form a basis of $T$. Let $\mathcal I\subset T$ be the ideal that the forms $F_r$ generate. The reduced
monomials that do not lie in $\mathcal I$ span the quotient $T/\mathcal I$. So $\nd(F_r,\,r\in\mathfrak R)$ is at most the probability that
a uniformly random reduced monomial $w$ does not lie in $\mathcal I$. The $22Ng$ exponents of $w$ are independent, and each of them is
uniform below the truncation of its variable.

Let $w_\delta$ be the part of $w$ in the variables of the copy $\delta$. We say that $w_\delta$ \emph{contains} the block $i$ if
$M_{\delta,i}$ divides $w_\delta$, the end part $i$ if $E'_{\delta,i}$ divides $w_\delta$, and the closing part $i$ if $E_{\delta,i,N}$
divides $w_\delta$. In the last case $E_{\delta,i,t}$ divides $w_\delta$ for every $t\le N$. We say that $w_\delta$ \emph{skips} the block
$i$ if the anchor $\varepsilon_1$ of this block divides $w_\delta$ and its anchor $\varepsilon_2$ does not. So $w_\delta$ does not contain a
block that it skips.

Each of these four properties depends only on the $22$ exponents for the index $i$ and the copy $\delta$, and it is a condition on single
exponents. Each condition is a lower bound that is at most half of the truncation, or it prescribes the exponent of an anchor. Here we use
that all exponents in \eqref{words:monomials} are at most $10N$. So each condition holds with probability at least $1/2$, and each of the
four properties has probability at least $2^{-22}$.

\medskip\noindent\textbf{Bad pairs.} We call the blocks with $i<\lfloor N/2\rfloor$ the \emph{main range} and the other blocks the
\emph{reserve}. We need the reserve to make the number of blocks in a row even. Let $\delta\neq\gamma$ be two copies. The ordered pair
$(\delta,\gamma)$ is \emph{bad} if one of the following statements is true:
\begin{enumerate}
\item[(1)] No block of the main range is contained in both $w_\delta$ and $w_\gamma$.
\item[(2)] No block of the main range is contained in $w_\delta$ and skipped by $w_\gamma$.
\item[(3)] No block of the reserve, or no closing part, or no end part is contained in $w_\delta$.
\end{enumerate}
We count (3) as three statements. Each of the five statements says that a certain event fails for all indices of a set with at least
$\lfloor N/2\rfloor$ elements. For one index the event has probability at least $2^{-44}$, and the events for different indices are
independent. So with $p=2^{-44}$ we have
\begin{equation}\label{elim:bad}
   \Pro\big((\delta,\gamma)\text{ is bad}\big)\ \le\ \eta,\qquad \eta=5\,(1-p)^{\lfloor N/2\rfloor} .
\end{equation}

\begin{lemma}[Cancellation]\label{cancel}
Let $g\ge2$, and let $\Delta$ be a set of more than $g/2$ copies such that no pair $(\delta,\gamma)$ of different elements of $\Delta$ is
bad for the reduced monomial $w$. Then $w\in\mathcal I$.
\end{lemma}
\begin{proof}
\emph{Choice of the rows.} Since $g\ge2$, the set $\Delta$ has at least two elements. So every $\delta\in\Delta$ is the first element of a
pair that is not bad. As (3) is false for this pair, $w_\delta$ contains a block of the reserve, a closing part $a_\delta$ and an end part
$a'_\delta$. Let $S_\delta$ be the set of all blocks of the main range that $w_\delta$ contains. If their number is odd, add one block of
the reserve that $w_\delta$ contains. Then $r_\delta=(S_\delta,a_\delta,a'_\delta)$ is a row, and $F_{r_\delta,\delta}$ divides $w_\delta$.
So
\[
   w=w_0\prod_{\delta\in\Delta}F_{r_\delta,\delta}
\]
with a monomial $w_0$. A block of the main range lies in $S_\delta$ if and only if $w_\delta$ contains it.

\emph{Elimination.} The ideal $\mathcal I$ contains $F_{r_\delta}=\sum_\gamma F_{r_\delta,\gamma}$. So modulo $\mathcal I$ we may replace
$F_{r_\delta,\delta}$ by $-\sum_{\gamma\ne\delta}F_{r_\delta,\gamma}$, for every $\delta\in\Delta$. We expand the product. Up to the sign,
every term has the form
\[
   w_0\prod_{\delta\in\Delta}F_{r_\delta,\varphi(\delta)}
\]
for a map $\varphi$ from $\Delta$ to the set of all copies with $\varphi(\delta)\ne\delta$ for all $\delta$. We show that each term contains
the square of an anchor. So it is zero in $T$.

First suppose that $\varphi(\delta)=\gamma\in\Delta$ for some $\delta\in\Delta$. As (2) is false for $(\delta,\gamma)$, there is a block $i$
of the main range that $w_\delta$ contains and $w_\gamma$ skips. So $i\in S_\delta$, and the anchor $\varepsilon_1$ of the block $i$ in the
copy $\gamma$ divides $F_{r_\delta,\gamma}$. This anchor also divides $w_\gamma$, but not $F_{r_\gamma,\gamma}$, because $i\notin S_\gamma$.
So it divides $w_0$. Hence the term contains its square.

Now suppose that $\varphi$ maps $\Delta$ into the complement of $\Delta$. The complement has fewer elements than $\Delta$. So
$\varphi(\delta)=\varphi(\delta')=\gamma$ for two different elements $\delta,\delta'$ of $\Delta$. As (1) is false for $(\delta,\delta')$,
there is a block $i$ of the main range that both $w_\delta$ and $w_{\delta'}$ contain. So $i\in S_\delta\cap S_{\delta'}$, and the term
contains $M_{\gamma,i}^2$.
\end{proof}

\medskip\noindent\textbf{Many disjoint bad pairs.} Suppose that there is no set $\Delta$ as in Lemma~\ref{cancel}. Choose as many disjoint
pairs $\{\delta,\gamma\}$ of copies as possible such that $(\delta,\gamma)$ or $(\gamma,\delta)$ is bad. The copies outside these pairs
contain no bad pair. So their number is at most $g/2$, and there are at least $g/4$ disjoint pairs. Put $h=\lceil g/4\rceil$. For $h$ given
ordered pairs without common elements, the events that they are bad are independent. By \eqref{elim:bad} all of them are bad with
probability at most $\eta^h$. There are at most $(g^2)^h$ choices of the $h$ pairs. With Lemma~\ref{cancel} we get
\begin{equation}\label{elim:count}
   \nd\big(F_r,\,r\in\mathfrak R\big)\ \le\ \Pro(w\notin\mathcal I)\ \le\ (g^2\eta)^h .
\end{equation}

\begin{proof}[Proof of Proposition~\ref{elimination}]
Let $c_1=p/24$ and $N\ge N_1=8/p+2$. As $5\le e^2$ and $\lfloor N/2\rfloor\ge(N-1)/2$, we have
\[
   \eta\ \le\ \exp\Big(2-\frac{p(N-1)}2\Big)\ \le\ \exp\Big(-\frac{pN}4\Big).
\]
If $g\le\exp(c_1N)$, then $g^2\eta\le\exp(pN/12-pN/4)=\exp(-pN/6)$. By \eqref{elim:count} and $h\ge g/4$ the normalized dimension is at most
$\exp(-pNh/6)\le\exp(-pNg/24)=\exp(-c_1Ng)$.
\end{proof}

\sect{Proof of the two theorems}\label{sec:end}

We now prove Theorems~\ref{main} and~\ref{types}, except for Proposition~\ref{weights}, which is the subject of the next section. It
remains to choose $N$ and $g$. Proposition~\ref{elimination} requires $g\le\exp(c_1N)$, so we take $N$ of order $\log n$. All truncations
are at most $20N$. By Lemma~\ref{sample} a slot then costs a constant times $N^2$ strands. A copy has $464N$ slots, so it costs a constant
times $N^3$ strands. This leaves room for a number $g$ of copies of order $n/N^3$. Each copy contributes $c_1N$ to the exponent, so the
exponent is of order $n/N^2$.

\begin{proof}[Proof of Theorems~\ref{main} and~\ref{types}]
Let $c_1$ and $N_1$ be the constants of Proposition~\ref{elimination}. Put $c_0=1/c_1+1$, $C_1=22400\cdot465$ and
\[
   N=\lceil c_0\log n\rceil,\qquad g=\Big\lfloor\frac n{C_1N^3}\Big\rfloor .
\]
Let $n$ be large. Then $N\ge N_1$, $N\le2c_0\log n$ and $n/(C_1N^3)\ge2$. So we have $g\ge2$ and $g\ge n/(2C_1N^3)$. Moreover
$g\le n\le\exp(c_1N)$, because $c_0c_1\ge1$.

Take the word $\varpi$ of length $\ell=464Ng$ and the weight systems $W_r$ from Section~\ref{sec:words}. By \eqref{words:degree} their
degrees are between $1$ and $20N^2$, and $20N^2\le C(\log n)^2$ with $C=80c_0^2$. Let $L$ be an oriented knot, and let $q_L$ be the
probability that $v(K_n)=v(L)$ for all invariants $v$ of finite type of order at most $C(\log n)^2$. Proposition~\ref{fibres} for the
family of all $W_r$ bounds $q_L$ by a mean of normalized dimensions. Lemma~\ref{sample} with $H=20N$ and
Propositions~\ref{leading} and~\ref{elimination} bound this mean. As $m=2n+1$, we get
\begin{equation}\label{end:sum}
   q_L\ \le\ \exp(-c_1Ng)+\lambda^{2n+1}\Big(\frac\pi2\Big)^{464Ng},\qquad
   \lambda=1-\frac1{14}\Big(1-\cos\frac\pi{40N}\Big).
\end{equation}
The first term is at most $\exp(-c_1n/(2C_1N^2))$. For the second term we use that $1-\cos\theta\ge2\theta^2/\pi^2$ for $|\theta|\le\pi$.
So $\lambda\le1-1/(11200N^2)\le\exp(-1/(11200N^2))$. We also have $\pi/2<e$ and $464Ng\le464n/(C_1N^2)\le n/(22400N^2)$. So the second
term is at most
\[
   \exp\Big(-\frac{2n+1}{11200N^2}+464Ng\Big)\ \le\ \exp\Big(-\frac{3n}{22400N^2}\Big).
\]
Let $c_2=\min(c_1/(2C_1),1/22400)$ and $c=c_2/(8c_0^2)$. Since $N^2\le4c_0^2(\log n)^2$, we get
\[
   q_L\ \le\ 2\exp\Big(-\frac{c_2n}{N^2}\Big)\ \le\ 2\exp\Big(-\frac{2cn}{(\log n)^2}\Big)\ \le\ \exp\Big(-\frac{cn}{(\log n)^2}\Big)
\]
for all large $n$. The constants $c_0,c_1,c_2,c,N_1,C_1,C$ are absolute, and ``large'' does not depend on $L$. This proves
Theorem~\ref{types}. If $K_n$ has the type of $L$, all invariants agree on $K_n$ and $L$. So Theorem~\ref{main} follows.
\end{proof}

The constants are $c_1=2^{-44}/24$, $c_0\approx4\cdot10^{14}$, $C\approx1.4\cdot10^{31}$ and $c\approx8\cdot10^{-53}$. The strongest
condition on $n$ is $n\ge2C_1N^3$, and it holds for $n\ge4\cdot10^{57}$. We made no attempt to find better constants. The word $\varpi$
only serves to bound a dimension. Nothing in the proof has to be computed.

\sect{The weight systems}\label{sec:weights}

We now prove Proposition~\ref{weights}. The numbers $t$, $J_1,\dots,J_t$, $J'$, $b$ and $d$ are fixed as there.

The weight system comes from differential operators with a parameter $\hbar$ that satisfy the relations of the matrix units of
$\mathfrak{gl}_{t+3}$ up to the factor $\hbar$. Then $\widehat W(l_1\cdots l_{2d})$ is a coefficient of the value of a product of operators,
one for each letter. For brackets of letters only the lowest power of $\hbar$ matters. At this order the operators become commuting
variables, and the bracket with a letter becomes a derivation. So the two brackets whose commutator defines $\Theta_W$ become traces of
products of matrices, and their product becomes a sum over closed walks on $t+3$ indices. We take the coefficient of a monomial in which
every index occurs. So only walks through all indices count, and the weight of such a walk is that of a star, in which one index is joined
to all others. In part (c) the sum over the stars is a nonzero multiple of $\binom{2b}b$.

\medskip\noindent\textbf{Weight systems from an invariant tensor.} The following construction is well known for Lie algebras \cite{bn}.
We need it for operators.

\begin{lemma}\label{w-tensor}
Let $\cE$ be an associative algebra over $\C$ with unit, $\Omega$ a finite set with an involution $\iota$, and
$(E_\alpha)_{\alpha\in\Omega}$ a family in $\cE$ with
\begin{equation}\label{w-inv}
   \sum_{\alpha\in\Omega}\big([E_\beta,E_\alpha]\,u\,E_{\iota(\alpha)}+E_\alpha\,u\,[E_\beta,E_{\iota(\alpha)}]\big)=0
   \quad(\beta\in\Omega,\ u\in\cE),\qquad \sum_{\alpha\in\Omega}E_\alpha E_{\iota(\alpha)}=0 .
\end{equation}
Let $\ev$ be a linear functional on $\cE$. For a chord word with the places $1,\dots,2d$ let
$W=\sum_\varphi\ev(E_{\varphi(1)}\cdots E_{\varphi(2d)})$, where $\varphi$ runs through the maps $\{1,\dots,2d\}\to\Omega$ with
$\varphi(j)=\iota(\varphi(i))$ for any two places $i\neq j$ with the same label. Then $W$ is a weight system of degree $d$.
\end{lemma}
\begin{proof}
By definition $W$ does not depend on the names of the labels. A map $\varphi$ is given by its values at one place of each label. The Leibniz
rule and \eqref{w-inv} give the following rule $(*)$. If a product contains both places of a label, then the two terms of its bracket with
$E_\beta$ for these places cancel after summation over the value at this label.

In the four-term relation one end of a chord passes both ends of another chord. Let $\beta$ be the value at the end that moves. For fixed
values at all labels except that of the other chord, the four terms add up to $\ev(u_1Su_2)$, where $S$ is the first sum in \eqref{w-inv}
and $u_1,u,u_2$ are products of the other factors. So the relation holds. If the first place of a word moves to the end, then $E_\beta u$
becomes $uE_\beta$. By $(*)$ only the second place with the same label contributes to the difference $[E_\beta,u]$. It gives the factor
$[E_\beta,E_{\iota(\beta)}]$, which changes its sign if $\beta$ and $\iota(\beta)$ are exchanged. So the sum over $\beta$ is zero, and $W$
is invariant under rotation. Now let the first place belong to an isolated chord. All labels between its two places occur there twice. So
$(*)$ allows us to move $E_\beta$ over the factors between them. This gives a factor $E_\beta E_{\iota(\beta)}$, and the sum is zero by
\eqref{w-inv}.
\end{proof}

\medskip\noindent\textbf{The operators.} Let $I=\{0,1,\dots,t+2\}$ and $\kk=\C[\hbar,y_0,\dots,y_{t+2}]$. Let $\Omega$ consist of the pairs
$(i,j)\in I\times I$ and two more elements $+$ and $-$. It has the involution $\iota(i,j)=(j,i)$, $\iota(\pm)=\mp$. Let $\cM$ be the ring
of polynomials over $\kk$ in variables $z_{ij}$ with $i,j\in I$ and $x_{l,\alpha}$ with a letter $l$ and $\alpha\in\Omega$. We use the
following $\kk$-linear operators on $\cM$, where a variable stands for the multiplication by it and $E_\alpha=E_{ij}$ for $\alpha=(i,j)$:
\begin{equation}\label{w-def}
\begin{split}
   E_{ij}&=y_jz_{ij}+\hbar\sum_{k\in I}z_{ik}\frac{\partial}{\partial z_{jk}},\qquad E_+=1,\qquad
   E_-=-\frac12\sum_{i,j\in I}E_{ij}E_{ji},\\
   X_{l,\alpha}&=x_{l,\alpha}+\hbar\sum_{l'}\omega(l,l')\frac{\partial}{\partial x_{l',\iota(\alpha)}},\qquad
   L_l=\sum_{\alpha\in\Omega}E_\alpha X_{l,\alpha}.
\end{split}
\end{equation}
The \emph{vacuum value} $\vac u\in\kk$ of an operator $u$ is the value of the polynomial $u(1)$ at $z_{ij}=\delta_{ij}$ and
$x_{l,\alpha}=0$. The elements $+$ and $-$ serve the one-term relation: in the second sum in \eqref{w-inv} they cancel the Casimir
operator $\sum_{i,j}E_{ij}E_{ji}$.

Let $\nu=(\nu_0,\dots,\nu_{t+2})=(b,\,b,\,J'+2,\,J_1+2,\dots,J_t+2)$ and $y^\nu=\prod_iy_i^{\nu_i}$. For $F\in\kk$ let
$[\hbar^ky^\nu]F$ be the coefficient of $\hbar^ky^\nu$ in $F$, and let $[y^\nu]F=[\hbar^0y^\nu]F$.

\begin{lemma}\label{w-ops}
(a) We have $[E_{ij},E_{kr}]=\hbar(\delta_{jk}E_{ir}-\delta_{ir}E_{kj})$ and $[X_{l,\alpha},X_{l',\beta}]=2\hbar\,\omega(l,l')\,
\delta_{\beta,\iota(\alpha)}$. All $E_\alpha$ commute with all $X_{l,\beta}$.
(b) All $E_\alpha$ commute with $E_+$ and $E_-$, and the family $(E_\alpha)_{\alpha\in\Omega}$ satisfies \eqref{w-inv}.
(c) Let $W$ be the weight system of Lemma~\ref{w-tensor} for this family and the functional $\ev(u)=[\hbar^{d+t+1}y^\nu]\vac u$. Then
\begin{equation}\label{w-hat}
   \widehat W(l_1l_2\cdots l_{2d})=[\hbar^{2d+t+1}y^\nu]\,\vac{L_{l_1}L_{l_2}\cdots L_{l_{2d}}}\qquad\text{for all letters }l_1,\dots,l_{2d}.
\end{equation}
\end{lemma}
\begin{proof}
(a) For polynomials $f,f'$ and derivations $D,D'$ of $\cM$ we have $[f+\hbar D,f'+\hbar D']=\hbar\big(D(f')-D'(f)+\hbar[D,D']\big)$. The
derivations $D_{ij}=\sum_kz_{ik}\,\partial/\partial z_{jk}$ satisfy $D_{ij}(z_{kr})=\delta_{jk}z_{ir}$ and
$[D_{ij},D_{kr}]=\delta_{jk}D_{ir}-\delta_{ir}D_{kj}$. This gives the first relation. The second one holds because $\omega$ is skew. The
operators $E_\alpha$ and $X_{l,\beta}$ act on different variables, so they commute.

(b) By (a) the sum of $[E_{ij},E_{kr}]uE_{rk}$ over all $k,r$ is $\hbar\big(\sum_rE_{ir}uE_{rj}-\sum_kE_{kj}uE_{ik}\big)$, and the sum of
$E_{kr}u[E_{ij},E_{rk}]$ is its negative. For $u=1$ this gives $[E_{ij},E_-]=0$. So $E_\pm$ commute with all $E_\alpha$, and the first
part of \eqref{w-inv} follows. The second part holds by the choice of $E_-$.

(c) By (a) the product $L_{l_1}\cdots L_{l_{2d}}$ is the sum of $E_{\varphi(1)}\cdots E_{\varphi(2d)}\,X_{l_1,\varphi(1)}\cdots
X_{l_{2d},\varphi(2d)}$ over all maps $\varphi:\{1,\dots,2d\}\to\Omega$. The $E_\alpha$ act on the variables $z$ and the $X_{l,\alpha}$ on
the variables $x$. So the vacuum value of each summand is the product of two vacuum values. In the second one every derivative must remove
the variable of a factor further to the right, and no variable may be left. So it is the sum over all perfect matchings $M$ of the products
of $\hbar\,\omega(l_i,l_j)\,\delta_{\varphi(j),\iota(\varphi(i))}$ over the pairs $\{i,j\}\in M$ with $i<j$. This is Wick's formula. Since
$M$ has $d$ pairs, \eqref{w-hat} follows.
\end{proof}

\medskip\noindent\textbf{From the commutator to two operators.} Now we write $\Theta_W$ as a coefficient of the vacuum value of a product of
two operators. From now on $W$ is the weight system in Lemma~\ref{w-ops}(c). Let $\chi,v\geq0$ and pairs
$(p_0,q_0),\dots,(p_v,q_v),(p',q')$ of nonnegative integers be given. Put $\mathbf A=A(\chi;p_0,q_0)$ and
$\mathbf B=\ad_{B(p_1,q_1)}\cdots\ad_{B(p_v,q_v)}R(p',q')$, and let $\Theta=\widehat W([\mathbf A,\mathbf B])$ be the number
$\Theta_W(\dots)$ of Proposition~\ref{weights}. All words in $\mathbf A$ have the length $|\mathbf A|=\chi+p_0+q_0+5$, and all words in
$\mathbf B$ the length $|\mathbf B|=\sum_{i=1}^v(p_i+q_i+5)+p'+q'+5$. For $\psi\in\cF$ and elements $u_l$ of an algebra, one for each
letter $l$, let $\psi(u)$ arise from $\psi$ by replacing every letter $l$ by $u_l$.

We use two simpler versions of $L_l$. For all letters $l$ let $L^\circ_l=\sum_{i,j\in I}E_{ij}X_{l,(i,j)}$. For the letters $l$ of $\mathbf
A$ let $L'_l=L^\circ_l$ if $l$ is $e_{\col C}$ or $f_{\col C}$, and $L'_l=\sum_{i,j\in I}E_{ij}\,\partial/\partial x_{f_\kappa,(j,i)}$ if
$l=e_\kappa$ with $\kappa\neq\col C$.

\begin{lemma}\label{w-product}
If $\Theta\neq0$, then $\chi=v$ and $|\mathbf A|+|\mathbf B|=2d$. If $|\mathbf A|+|\mathbf B|=2d$, then
\[
   \Theta=\big(1-(-1)^{|\mathbf A|}\big)\,[\hbar^{2d+t-\chi-2}y^\nu]\,\vac{\mathbf A(L')\,\mathbf B(L^\circ)} .
\]
\end{lemma}
\begin{proof}
On words of length other than $2d$ we have $\widehat W=0$. All words of $\mathbf A\mathbf B$ and $\mathbf B\mathbf A$ contain $\chi$ letters
$e_{\col X}$ and $v$ letters $f_{\col X}$, and $\omega$ pairs these only with each other. So $\Theta\neq0$ only if $\chi=v$.

If the first letter of a word of length $2d$ moves to the end, the chord words of the matchings are rotated, and one pair of each matching
changes its order. So $\widehat W$ changes its sign. Hence $\widehat W(\mathbf B\mathbf A)=(-1)^{|\mathbf A|}\,\widehat W(\mathbf A\mathbf
B)$, and \eqref{w-hat} gives $\Theta=(1-(-1)^{|\mathbf A|})[\hbar^{2d+t+1}y^\nu]\vac{\mathbf A(L)\mathbf B(L)}$.

Now we replace $L$ by $L^\circ$. By Lemma~\ref{w-ops} the operator $L_l-L_l^\circ=X_{l,+}+E_-X_{l,-}$ commutes with all
$L^\circ_{l'}$, and with $L_{l'}-L^\circ_{l'}$ if $\omega(l,l')=0$. In the innermost brackets of $\mathbf A$ and $\mathbf B$ we have
$\omega(l,l')=0$. So we can replace $L$ by $L^\circ$ in them, and then step by step in the outer brackets.

Let $\kappa\neq\col C$. Since $f_\kappa$ does not occur in $\mathbf A$, the multiplication by $x_{e_\kappa,(i,j)}$ commutes with all
operators in $\mathbf A(L^\circ)$. At the left end it gives the vacuum value zero. So in $\mathbf A(L^\circ)$ we can replace
$X_{e_\kappa,(i,j)}$ by $\hbar\,\partial/\partial x_{f_\kappa,(j,i)}$. Every word of $\mathbf A$ has $\chi+3$ such letters. This gives the
factor $\hbar^{\chi+3}$.
\end{proof}

\medskip\noindent\textbf{Symbols.} Now we study $\mathbf A(L')$ and $\mathbf B(L^\circ)$ at the lowest order in $\hbar$. We treat them at
the same time. Let $\Lambda_l$ be $L'_l$ for the letters $l$ of $\mathbf A$, or $L^\circ_l$ for all letters $l$. In both cases
$\Lambda_l=\sum_{i,j}E_{ij}Y_{l,ij}$ with operators $Y_{l,ij}$ that commute with all $E_{kr}$ and satisfy
$[Y_{l,ij},Y_{l',kr}]=2\hbar\,\omega(l,l')\,\delta_{jk}\delta_{ir}$.

Let $\cS$ be the ring of polynomials over $\C$ in commuting variables $\eta_{ij}$ and $\xi_{l,ij}$, with $i,j\in I$ and letters $l$. Let
$\eta$ and $\xi_l$ be the matrices of these variables. An operator $u$ has the \emph{symbol} $\sigma\in\cS$ if $u$ can be written as a
polynomial in $\hbar$, the $E_{ij}$ and the $Y_{l,ij}$ over $\C$ that becomes $\sigma$ if we replace $\hbar$ by $0$, $E_{ij}$ by $\eta_{ji}$
and $Y_{l,ij}$ by $\xi_{l,ij}$. We do not need that the symbol is unique. Derivations of $\cS$ act on matrices entry by entry. Let
$\partial_l$ be the derivation of $\cS$ with
\begin{equation}\label{w-der}
   \partial_l(\eta)=[\eta,\xi_l],\qquad \partial_l(\xi_{l'})=2\,\omega(l,l')\,\eta .
\end{equation}

\begin{lemma}\label{w-symbol}
The operator $\Lambda_l$ has the symbol $\tr(\eta\xi_l)$. If $u$ has the symbol $\sigma$, then $[\Lambda_l,u]=\hbar u'$ for an operator $u'$
with the symbol $\partial_l(\sigma)$. More generally, if $\psi\in\cF$ is a linear combination of iterated brackets of $k$ letters for which $\Lambda_l$ is defined, then
$[\psi(\Lambda),u]=\hbar^ku'$ for an operator $u'$ with the symbol $\psi(\partial)(\sigma)$.
\end{lemma}
\begin{proof}
The first claim follows from the definition. By the Leibniz rule we have to check the second one only for the generators. By the relations
above and Lemma~\ref{w-ops}(a), $[\Lambda_l,E_{ij}]$ and $[\Lambda_l,Y_{l',ij}]$ are $\hbar$ times operators with the symbols
$[\eta,\xi_l]_{ji}$ and $2\,\omega(l,l')\,\eta_{ij}$, as in \eqref{w-der}. The last claim follows by induction on $k$ from the Jacobi
identity.
\end{proof}

\medskip\noindent\textbf{Two letters of one colour.} The brackets $A(\chi;p,q)$, $B(p,q)$ and $R(p,q)$ are built in the same way around the
two letters of a colour, $\col C$ or $\col M$. The next lemma computes the effect of these letters. We use the following rule. If $D_1,D_2$
are derivations of $\cS$ with $D_i(\eta)=[\eta,U_i]$ and $D_1(U_2)=D_2(U_1)=0$, then $[D_1,D_2](\eta)=[\eta,[U_1,U_2]]$ by the Jacobi
identity.

\begin{lemma}\label{w-unit}
Let $e=e_\kappa$ and $f=f_\kappa$ for a colour $\kappa$. Let $D$ be a derivation of $\cS$ and $U$ a matrix over $\cS$ whose entries do not
contain the variables of $\xi_e$ and $\xi_f$. Suppose that $D(\eta)=[\eta,U]$, $D(\xi_e)=D(\xi_f)=0$ and $\partial_e(U)=0$. Put
$D_{p,q}=\ad_{\partial_f}^p\ad_{\partial_e}^q[D,\partial_e]$. Then, modulo the ideal generated by the entries of $\xi_e$ and $\xi_f$,
\[
   D_{p,q}([\eta,\xi_f])\equiv2(-2)^p\,p!\ \ad_\eta^{p+2}U\quad\text{if }p=q,\qquad D_{p,q}([\eta,\xi_f])\equiv0\quad\text{if }p\neq q .
\]
\end{lemma}
\begin{proof}
Let $D^{(0)}=D$ and $D^{(k+1)}=[\partial_e,D^{(k)}]$, so that $D_{p,q}=-\ad_{\partial_f}^pD^{(q+1)}$. Since $\partial_e$ and $D$ kill
$\xi_e$, the rule gives $D^{(k)}(\eta)=[\eta,\ad_{\xi_e}^kU]$ by induction. As $\partial_e(\xi_f)=2\eta$, we get the recursion
$D^{(0)}(\xi_f)=0$ and $D^{(k+1)}(\xi_f)=\partial_e\big(D^{(k)}(\xi_f)\big)-2\,[\eta,\ad_{\xi_e}^kU]$.

Let $\theta:\cS\to\cS[\tau]$ be the homomorphism with $\xi_e\mapsto\tau\eta$ and $\xi_f\mapsto0$ that fixes all other variables. Then
$\theta\circ\partial_f=-2\frac{d}{d\tau}\circ\theta$. Indeed both sides are derivations along $\theta$, and they agree on the variables:
both map $\xi_e$ to $-2\eta$ and all others to $0$. Similarly $\theta\circ\partial_e$ is a derivation along $\theta$ that kills $\eta$,
because $[\eta,\tau\eta]=0$. So it vanishes on the algebra $\cS_0$ generated by the entries of $\eta$ and the kernel of $\partial_e$. Since
$\partial_e$ maps $\cS_0$ to itself, the recursion shows that the entries of all $D^{(k)}(\xi_f)$ lie in $\cS_0$. Hence
$\theta\big(D^{(q+1)}(\xi_f)\big)=-2\,[\eta,\ad_{\tau\eta}^qU]=-2\,\tau^q\ad_\eta^{q+1}U$. As $\partial_f(\xi_f)=0$, we have
$D_{p,q}(\xi_f)=-\partial_f^p\big(D^{(q+1)}(\xi_f)\big)$. So $\theta(D_{p,q}(\xi_f))$ is the product of $2(-2)^p\ad_\eta^{q+1}U$ and the
$p$-th derivative of $\tau^q$. At $\tau=0$ this is $2(-2)^pp!\,\ad_\eta^{p+1}U$ for $p=q$ and $0$ for $p\neq q$. Every $\sigma\in\cS$ is
congruent to the value of $\theta(\sigma)$ at $\tau=0$ modulo the ideal of the lemma. Now the lemma follows from
$D_{p,q}([\eta,\xi_f])\equiv[\eta,D_{p,q}(\xi_f)]$.
\end{proof}

\medskip\noindent\textbf{The two traces.} Now we compute symbols of $\mathbf A(L')$ and $\mathbf B(L^\circ)$ up to terms that do not
contribute later. We call $\col G_0$ and $\col G_1$ the \emph{gap colours} and their four letters the \emph{gap letters}. Let
$\cG\subset\cS$ be the ideal generated by the entries of $\xi_l$ for all gap letters $l$. Let $\cN$ be the ideal generated by $\cG^2$ and
the entries of $\xi_{e_{\col M}}$ and $\xi_{f_{\col M}}$.

\begin{lemma}\label{w-traces}
(a) We have $\mathbf A(L')=\hbar^{|\mathbf A|-1}u_A$ for an operator $u_A$ with a symbol $\sigma_A$ such that, modulo the ideal generated by
the entries of $\xi_{e_{\col C}}$ and $\xi_{f_{\col C}}$,
\[
   \sigma_A\equiv2(-2)^{p_0}p_0!\ \tr\big(\ad_\eta^{p_0+2}([\xi_{e_{\col G_1}},\ad_{\xi_{e_{\col X}}}^\chi\xi_{e_{\col W}}])\,\xi_{e_{\col Z}}\big)
   \quad\text{if }p_0=q_0,\qquad\sigma_A\equiv0\quad\text{if }p_0\neq q_0 .
\]
(b) We have $\mathbf B(L^\circ)=\hbar^{|\mathbf B|-1}u_B$ for an operator $u_B$ with a symbol $\sigma_B$ such that, modulo $\cN$,
\[
   \sigma_B\equiv2\cdot2^{p'}p'!\,\prod_{i=1}^v\big(4\cdot2^{p_i}p_i!\big)\ \tr\big(\xi_{f_{\col G}}\,\ad_\eta^{p_1+2}\ad_{\xi_{f_{\col X}}}\cdots
   \ad_\eta^{p_v+2}\ad_{\xi_{f_{\col X}}}\ad_\eta^{p'+2}[\xi_{f_{\col W}},\xi_{f_{\col Z}}]\big)
\]
if $p'=q'$ and $p_i=q_i$ for $1\le i\le v$, and $\sigma_B\equiv0$ otherwise. Here $\col G=\col G_1$ if $v$ is even and $\col G=\col G_0$ if
$v$ is odd.
\end{lemma}
\begin{proof}
(a) In $\mathbf A$ all other letters act on $e_{\col Z}$ by brackets. By Lemma~\ref{w-symbol} each gives a factor $\hbar$, and we can take
$\sigma_A=D_{p_0,q_0}\,\partial_{f_{\col C}}\tr(\eta\xi_{e_{\col Z}})$, where $D_{p,q}$ is as in Lemma~\ref{w-unit} for the colour $\col C$
and $D=[\partial_{e_{\col G_1}},\ad_{\partial_{e_{\col X}}}^\chi\partial_{e_{\col W}}]$. The derivations in $D$ kill $\xi_l$ for all letters
$l$ of $\mathbf A$. So the rule before Lemma~\ref{w-unit} gives $D(\eta)=[\eta,U]$ with $U=[\xi_{e_{\col G_1}},\ad_{\xi_{e_{\col
X}}}^\chi\xi_{e_{\col W}}]$. As $D_{p_0,q_0}$ kills $\xi_{e_{\col Z}}$, we get $\sigma_A=\tr\big(D_{p_0,q_0}([\eta,\xi_{f_{\col
C}}])\,\xi_{e_{\col Z}}\big)$, and (a) follows from Lemma~\ref{w-unit}.

(b) For a gap colour $\col G$ let $D^{\col G}_{p,q}$ be the derivation $D_{p,q}$ of Lemma~\ref{w-unit} for the colour $\col M$,
$D=\partial_{f_{\col G}}$ and $U=\xi_{f_{\col G}}$. It kills $\xi_{f_\kappa}$ for all $\kappa\neq\col M$. We use induction on $v$. For $v=0$
we can take, as in (a), $\sigma_B=D^{\col G_1}_{p',q'}\,\partial_{f_{\col M}}\partial_{f_{\col W}}\tr(\eta\xi_{f_{\col Z}}) =\tr\big(D^{\col
G_1}_{p',q'}([\eta,\xi_{f_{\col M}}])\,[\xi_{f_{\col W}},\xi_{f_{\col Z}}]\big)$. So (b) follows from Lemma~\ref{w-unit} and the rule
$\tr(\ad_\eta^k(V)\,V')=(-1)^k\tr(V\,\ad_\eta^k(V'))$.

A block $B(p,q)$ gives the factor $\hbar^{p+q+5}$ and acts on the symbol by the derivation $\Delta_{\col G_0,\col G_1}+\Delta_{\col G_1,\col
G_0}$, where $\Delta_{\col G,\col G'}=\big[D^{\col G}_{p,q},[\partial_{f_{\col M}},[\partial_{f_{\col X}},\partial_{e_{\col G'}}]]\big]$.
Let the $\col G$-\emph{charge} of a monomial be its degree in the entries of $\xi_{e_{\col G}}$ minus its degree in those of $\xi_{f_{\col
G}}$. By \eqref{w-der}, $\partial_{e_{\col G}}$ raises the $\col G$-charge by one, $\partial_{f_{\col G}}$ lowers it by one, and the other
$\partial_l$ preserve it. So $\Delta_{\col G,\col G'}$ lowers the $\col G$-charge and raises the $\col G'$-charge by one. A variable of a
gap letter has the charge zero for one gap colour. This charge is not zero in its image, so the image lies in $\cG$. The other variables
have both charges zero. Both are not zero in the image, so it lies in $\cG^2$. By the Leibniz rule $\Delta_{\col G,\col G'}$ maps $\cN$ to
$\cN$.

For the induction step let $V$ be a matrix without variables of gap letters. Modulo $\cG^2$ a block acts only on the first factor of
$\tr(\xi_{f_{\col G'}}V)$. Here $\Delta_{\col G',\col G}(\xi_{f_{\col G'}})$ lies in $\cG^2$, because its charges are $-2$ and $1$. All
derivations in $\Delta_{\col G,\col G'}$ except $\partial_{e_{\col G'}}$ kill $\xi_{f_{\col G'}}$, and $\partial_{e_{\col G'}}(\xi_{f_{\col
G'}})=2\eta$. So $\Delta_{\col G,\col G'}(\xi_{f_{\col G'}})$ is $2D^{\col G}_{p,q}\,\partial_{f_{\col M}}\partial_{f_{\col
X}}(\eta)=2\,\big[D^{\col G}_{p,q}([\eta,\xi_{f_{\col M}}]),\,\xi_{f_{\col X}}\big]$. Hence the block maps $\tr(\xi_{f_{\col G'}}V)$ to
$2\tr\big(D^{\col G}_{p,q}([\eta,\xi_{f_{\col M}}])\,[\xi_{f_{\col X}},V]\big)$ modulo $\cG^2$. By Lemma~\ref{w-unit} this is
$4\cdot2^pp!\,\tr\big(\xi_{f_{\col G}}\,\ad_\eta^{p+2}[\xi_{f_{\col X}},V]\big)$ modulo $\cN$ for $p=q$ and $0$ for $p\ne q$.
\end{proof}

\medskip\noindent\textbf{Closed walks.} It remains to compute $[y^\nu]\vac{u_Au_B}$ for $\chi=v=t$. We write it as a sum over closed walks,
then over stars. For a sequence $\mu=(\mu_1,\dots,\mu_{t+2})$ of nonnegative integers put
$\St_\mu=\sum_s\prod_{k=1}^{t+2}(y_{s_k}-y_{s_0})^{\mu_k}$, where $s=(s_0,s_1,\dots,s_{t+2})$ runs through all orderings of $I$. We think of
$s$ as a star with the centre $s_0$, in which the edge from $s_0$ to $s_k$ has the exponent $\mu_k$.

\begin{lemma}\label{w-walk}
Let $\chi=v=t$ and $\mu=(p_0+2,\,p'+2,\,p_1+2,\dots,p_t+2)$. If all pairs $(p_i,q_i)$ and $(p',q')$ satisfy $p=q$, then the operators
$u_A,u_B$ of Lemma~\ref{w-traces} satisfy
\[
   [y^\nu]\,\vac{u_Au_B}=-2\gamma\,[y^\nu]\St_\mu,\qquad
   \gamma=2(-2)^{p_0}p_0!\cdot2\cdot2^{p'}p'!\cdot\prod_{i=1}^t\big(4\cdot2^{p_i}p_i!\big) .
\]
Otherwise $[y^\nu]\,\vac{u_Au_B}=0$.
\end{lemma}
\begin{proof}
\emph{The value at $\hbar=0$.} Let $\mathbf y$ be the diagonal matrix with the entries $y_0,\dots,y_{t+2}$. For $\hbar=0$ and
$z_{ij}=\delta_{ij}$ the operator $E_{ij}$ is the multiplication by the entry $(j,i)$ of $\mathbf y$, and $X_{l,(i,j)}$ is the
multiplication by $x_{l,(i,j)}$. We identify this variable with $\xi_{l,ij}$. Then $u_B(1)$ becomes $\sigma_B$ with $\eta=\mathbf y$. And
$u_A$ becomes the following action of $\sigma_A$: we put $\eta=\mathbf y$, and every $\xi_{e_\kappa,ij}$ with $\kappa\neq\col C$ acts as
$\partial/\partial\xi_{f_\kappa,ji}$. At the end all variables $\xi$ are put to zero. So the entries of $\xi_{e_{\col C}}$ and $\xi_{f_{\col
C}}$ in $\sigma_A$ contribute zero. By Lemma~\ref{w-traces}(a) we can replace $\sigma_A$ by $0$ if $p_0\neq q_0$, and otherwise by
$2(-2)^{p_0}p_0!\,P$ with $P=\tr\big(\ad_{\mathbf y}^{p_0+2}([\xi_{e_{\col G_1}},\ad_{\xi_{e_{\col X}}}^t\xi_{e_{\col W}}])\,\xi_{e_{\col
Z}}\big)$. The polynomial $P$ has degree one in $\xi_{e_{\col G_1}}$ and contains no other variables of the colours $\col G_0,\col G_1,\col
M$. So the elements of $\cN$ contribute zero. By Lemma~\ref{w-traces}(b) we can replace $\sigma_B$ by a multiple of
\[
   Q=\tr(\xi_{f_{\col G_1}}V),\qquad V=\ad_{\mathbf y}^{p_1+2}\ad_{\xi_{f_{\col X}}}\cdots\ad_{\mathbf y}^{p_t+2}\ad_{\xi_{f_{\col X}}}
   \ad_{\mathbf y}^{p'+2}[\xi_{f_{\col W}},\xi_{f_{\col Z}}].
\]
Let $F\in\C[y_0,\dots,y_{t+2}]$ be the value at $\xi=0$ of $P$ acting on $Q$. At $\hbar=0$ we get $\vac{u_Au_B}=\gamma F$ if all pairs
satisfy $p=q$, and $\vac{u_Au_B}=0$ otherwise.

\emph{The walks.} It remains to show that $[y^\nu]F=-2\,[y^\nu]\St_\mu$. Both $F$ and $\St_\mu$ are homogeneous of degree $\sum_k\mu_k$. So
we can assume that $\sum_k\mu_k=\sum_i\nu_i$. This number is even, because $J'+\sum_iJ_i$ is even. Every monomial of $P$ and $Q$ belongs to
a closed walk in $I$, where $\xi_{e_\kappa,ij}$ and $\xi_{f_\kappa,ij}$ stand for a step $i\to j$ of colour $\kappa$. There is one step of
each colour $\col Z,\col G_1,\col W$, and there are $t$ steps of colour $\col X$. At $\xi=0$ a monomial of $P$ gives a nonzero value only on
the monomial of $Q$ with the reversed steps. Since $\ad_{\mathbf y}^k$ multiplies the entry $(i,j)$ of a matrix by $(y_i-y_j)^k$, the
coefficient of a walk contains $y_i$ only if the walk visits $i$. All $\nu_i$ are positive. So only walks through all $t+3$ indices
contribute to $[y^\nu]F$. They visit each index once. So their monomials are products of different variables, and each such pair of
monomials contributes the product of its coefficients.

In $P$ the steps $\col Z$ and $\col G_1$ are neighbours. In $V$ we start with the word $\col W\col Z$ minus the word $\col Z\col W$ and
multiply $t$ times by $\col X$, from the left or with a minus sign from the right. So $\col Z$ and $\col G_1$ are neighbours in $Q$ only for
the two words $\col X^t\col W\col Z$ and $(-1)^{t+1}\col Z\col W\col X^t$ of $V$. For the first word the walks in $Q$ are
\[
   s_0\xrightarrow{\ \col G_1\ }s_3\xrightarrow{\ \col X\ }s_4\xrightarrow{\ \col X\ }\cdots\xrightarrow{\ \col X\ }s_{t+2}
   \xrightarrow{\ \col X\ }s_2\xrightarrow{\ \col W\ }s_1\xrightarrow{\ \col Z\ }s_0
\]
with an ordering $s$ of $I$. For $t=0$ the walk is $s_0\to s_2\to s_1\to s_0$ with the colours $\col G_1,\col W,\col Z$. All matrix entries
that occur here in $V$ have the form $(s_k,s_0)$. So the coefficient in $Q$ is
$(y_{s_2}-y_{s_0})^{p'+2}\prod_{i=1}^t(y_{s_{i+2}}-y_{s_0})^{p_i+2}$. The coefficient of the reversed walk in $P$ is
$-(-1)^t(y_{s_1}-y_{s_0})^{p_0+2}$. As $t$ is even, the product is minus the summand of $s$ in $\St_\mu$. For the second word the walks are
reversed. Then the sign $(-1)^{t+1}$ is in $Q$ and not in $P$, and all differences change their sign. Since $\sum_k\mu_k$ is even, we get
the same product again.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{weights}]
Since $\vac{\mathbf A(L')\mathbf B(L^\circ)}=\hbar^{|\mathbf A|+|\mathbf B|-2}\,\vac{u_Au_B}$, Lemma~\ref{w-product} gives
\begin{equation}\label{w-theta}
   \Theta=\big(1-(-1)^{|\mathbf A|}\big)\,[\hbar^{t-\chi}y^\nu]\,\vac{u_Au_B}\qquad\text{if }|\mathbf A|+|\mathbf B|=2d .
\end{equation}
Let $\Theta\neq0$. Then $\chi=v$ and $|\mathbf A|+|\mathbf B|=2d$ by Lemma~\ref{w-product}, and \eqref{w-theta} gives $\chi\leq t$. This is
(a).

Suppose in addition that $v=t$. Then $\chi=t$, and by Lemma~\ref{w-walk} all pairs satisfy $p=q$ and $[y^\nu]\St_\mu\neq0$. So $y^\nu$
occurs in $\prod_{k\geq1}(y_{s_k}-y_{s_0})^{\mu_k}$ for an ordering $s$ of $I$. For $k\geq1$ the variable $y_{s_k}$ occurs in one factor
only. So we have $\nu_{s_k}\leq\mu_k$ for all $k\geq1$ and $\nu_{s_0}=\sum_{k\geq1}(\mu_k-\nu_{s_k})$, and the coefficient of $y^\nu$ is
$\prod_{k\geq1}(-1)^{\mu_k-\nu_{s_k}}\binom{\mu_k}{\nu_{s_k}}$. Since all $\nu_i$ are at most $b$, this gives
$p_0+2=\mu_1\leq\nu_{s_1}+\nu_{s_0}\leq2b$. If $p_0=2b-2$, then $\nu_{s_0}=\nu_{s_1}=b$ and $\mu_k=\nu_{s_k}$ for all $k\geq2$. As
$\nu_0=\nu_1=b$, the numbers $\mu_2,\dots,\mu_{t+2}$ are then $\nu_2,\dots,\nu_{t+2}$ in some order. In other words, $p',p_1,\dots,p_t$ are
$J',J_1,\dots,J_t$ in some order. This is (b). The coefficient of $y^\nu$ is $(-1)^b\binom{2b}b$ in this case.

For (c) let $\chi=v=t$, $(p_0,q_0)=(2b-2,2b-2)$, $(p_i,q_i)=(J_i,J_i)$ for $i\geq1$, and $(p',q')=(J',J')$. Then
$|\mathbf A|+|\mathbf B|=(t+4b+1)+\sum_i(2J_i+5)+(2J'+5)=2d$, and $|\mathbf A|$ is odd. So \eqref{w-theta} and Lemma~\ref{w-walk}
give $\Theta=-4\gamma\,[y^\nu]\St_\mu$ with $\gamma\neq0$ and $\mu=(2b,\nu_2,\dots,\nu_{t+2})$. By the last paragraph $[y^\nu]\St_\mu$ is
$(-1)^b\binom{2b}b$ times the number of orderings $s$ for which $y^\nu$ occurs. One of them is $s=(0,1,\dots,t+2)$. So $\Theta\neq0$.
\end{proof}
\sect{What the leading parts cannot give}\label{limits}

The proof replaces each invariant by its part of top degree. By Lemma~\ref{fibre}, the dimension of the quotient by these forms bounds the
number of values of the bits that give a fixed knot. The next result shows that this method loses at least the factor $(\log n)^2$ in the exponent compared with exponential decay, unless we use
very many invariants. It holds for every choice of the letters, and it says nothing
about the true probability.

\begin{proposition}\label{ceiling}
Let $B>0$. For all $m\ge m_0(B)$ the following holds for every word $l$ of length $m$ in the $14$ letters. Let $\cW$ be a set of weight
systems of positive degrees such that for every $d$ the members of degree $d$ span a vector space of dimension at most $\exp(B\sqrt d)$.
Then
\[
   \nd\big((2,\dots,2);\,\cP_W(l),\,W\in\cW\big)\ \ge\ \exp\Big(-\frac{(1+B^2)^2m}{(\log m)^2}\Big).
\]
\end{proposition}
\begin{proof}
Let $R=T(2,\dots,2)$, and let $\mathcal I\subset R$ be the ideal that the forms generate. The form $\cP_W(l)$ is linear in $W$. So we can
assume that $\cW$ contains a number $a_d\le\exp(B\sqrt d)$ of weight systems of each degree $d$. Their forms have degree $2d$, so they
vanish in $R$ if $2d>m$, and we can assume that $a_d=0$ for these $d$.

For a graded quotient $M$ of $R$ with Hilbert series $h_M(q)=\sum_iq^i\dim M_i$ and a form $P$ of degree $D$ we have
$h_{M/PM}(q)\ge(1-q^D)h_M(q)$ for $0<q<1$, because $\dim(PM)_i\le\dim M_{i-D}$. So the Hilbert series $h(q)=\sum_ih_iq^i$ of
$R/\mathcal I$ satisfies
\[
   h(q)\ \ge\ (1+q)^me^{-U},\qquad U=\sum_{d\ge1}a_d\log\frac1{1-q^{2d}} .
\]
Since $h_i\le\binom mi$, the Cauchy--Schwarz inequality gives
$h(q)^2\le\big(\sum_ih_i\big)\big(\sum_i\binom miq^{2i}\big)=(1+q^2)^m\dim R/\mathcal I$. Put $q=e^{-s}$ with $0<s\le1/2$. We have
$2(1+q^2)/(1+q)^2=1+\tanh^2(s/2)\le e^{s^2/4}$, and we get
\[
   \log\frac{2^m}{\dim R/\mathcal I}\ \le\ \frac{ms^2}4+2U .
\]
Now $\log\frac1{1-q^{2d}}\le\frac{q^{2d}}{1-q^2}\le\frac{e^{-2ds}}s$, and $B\sqrt d\le ds+\frac{B^2}{4s}$. So
\[
   U\ \le\ \frac1s\sum_{d\ge1}e^{B\sqrt d-2ds}\ \le\ \frac1s\,e^{B^2/(4s)}\sum_{d\ge1}e^{-ds}\ \le\ \frac1{s^2}\,e^{B^2/(4s)} .
\]
Choose $s=(1+B^2)/\log m$. Then $B^2/(4s)\le\frac14\log m$, and $U\le(\log m)^2m^{1/4}$. For large $m$ the right side of the inequality
for $\log(2^m/\dim R/\mathcal I)$ is therefore at most $(1+B^2)^2m/(\log m)^2$.
\end{proof}

The weight systems $W_r$ of our proof satisfy the hypothesis with an absolute constant $B$. Indeed the degree $d$ of a row
$r=(S,a,a')$ is the sum of $2b(a)+3+J'(a')$ and of the numbers $2i+3$ with $i\in S$, which are different. So for given $a$ and $a'$ there
are at most $p(d)$ rows of degree $d$, where $p$ is the partition function. Since $a,a'<N\le d$, there are at most $d^2p(d)$ rows of
degree $d$, and $p(d)\le e^{\pi\sqrt{2d/3}}$ \cite{erdos}. The weight systems of degree $d$ that come from the Lie algebras
$\mathfrak{gl}_r$ span a space of dimension at most $p(d)$ times a polynomial in $d$ \cite[Section~7]{dasbach}. So
Proposition~\ref{ceiling} also covers the leading parts of all invariants of finite type that come from the HOMFLYPT polynomial and its
cablings.

Products do not help. The product of two weight systems sums the products of their values over all ways to split the chords of a diagram
into two sets of the right sizes. Its form at a word is the product of the two forms, so it lies in the ideal that the two forms generate.
Hence we may add to $\cW$ all products of its members, and Proposition~\ref{ceiling} remains true.

So this method can give a better order than $n/(\log n)^2$ only if the dimension of the space of weight systems of degree $d$,
modulo products, is not bounded by $\exp(B\sqrt d)$ for any constant $B$. We do not know whether this is the case. The best lower bound that
we know for this dimension is that of Dasbach \cite{dasbach}: it grows faster than $\exp(B\sqrt d)$ for every $B<\pi\sqrt{2/3}$, see also
\cite[Section~14.5]{cdm}. Other ways to go further would be to use the lower terms of the invariants, or to replace
Lemma~\ref{fibre} by a better bound.

\sect{Formal verification}\label{sec:status}

The archive \cite{archive} contains a proof of Theorems~\ref{main} and~\ref{types} in Lean~4.37.1 with the library Mathlib at
version~4.37.1. Table~\ref{tab:lean} lists the main statements. They depend only on the three standard axioms of Lean.

\begin{table}[!htp]
\centering\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement in the paper & Theorem in Lean, with its file\\
\midrule
Theorem~\ref{main} & \texttt{petalKnot\_prob\_le\_exp} in \texttt{PetalProbability}\\
Theorem~\ref{types} & \texttt{petalKnot\_finiteType\_le\_exp} in \texttt{PetalProbability}\\
Theorem~\ref{kontsevich}, assumed & \texttt{KontsevichTheorem} in \texttt{Knots}\\
Only the order of the heights matters & \texttt{IsPetalKnot.type\_eq} in \texttt{Petal}\\
Star diagram of $K_n$ & \texttt{exists\_starCurve\_type\_eq} in \texttt{Petal}\\
Lemma~\ref{cross} & \texttt{setCoeff\_crossBit} in \texttt{Star}\\
Lemma~\ref{top} & \texttt{exists\_cubeFun} in \texttt{Star}\\
Lemma~\ref{fibre} & \texttt{card\_le\_qdim} in \texttt{Star}\\
Proposition~\ref{fibres} & \texttt{petalProb\_le} in \texttt{Star}\\
Lemma~\ref{semi} & \texttt{finite\_qdim\_lt} in \texttt{Truncated}\\
Lemma~\ref{subst} & \texttt{ndim\_subst} in \texttt{Substitution}\\
Lemma~\ref{lead} & \texttt{qdim\_leading} in \texttt{Truncated}\\
Lemma~\ref{sample} & \texttt{sampling} in \texttt{Sampling}\\
Proposition~\ref{weights} & \texttt{exists\_weight} in \texttt{RowWeight}\\
Proposition~\ref{leading} & \texttt{exists\_ndim\_fullWord\_le} in \texttt{Word}\\
Proposition~\ref{elimination} & \texttt{elimination} in \texttt{Rows}\\
\bottomrule
\end{tabular}
\caption{The main statements in Lean. All names belong to the namespace \texttt{Petaluma}. The names of all files begin with
\texttt{Petaluma}, and the table leaves this prefix out.}\label{tab:lean}
\end{table}

\medskip\noindent\textbf{The statements.} In Lean an oriented knot is a smooth map $\gamma:\mathbb R\to\mathbb R^3$ of period $2\pi$
whose velocity is never zero, such that $\gamma(s)=\gamma(t)$ holds only if $s-t$ is a multiple of $2\pi$. Two knots have the same type if
a smooth family of knots joins them. For every permutation the two theorems take an arbitrary knot over the petal curve $\rho_1$ whose
strands have the heights given by the permutation. It is also proved that such knots exist and that their type depends only on the
permutation. The probability is the number of permutations with the property in question, divided by $(2n+1)!$. So the formal
statements contain the whole model.

\medskip\noindent\textbf{The assumption.} Both theorems have exactly one hypothesis, Kontsevich's theorem in the form of
Theorem~\ref{kontsevich}. In Lean a singular knot is given together with a smooth family of curves that contains all its resolutions,
with one parameter for every double point. Our definitions of knots, singular knots and Kontsevich's theorem follow the library
\cite{qt}, which contains a Lean proof of this theorem for an older version of Lean. We did not check that proof, and we have not
connected its theorem with ours.

\medskip\noindent\textbf{Lean and the text.} Sections~\ref{sec:bits} to~\ref{sec:weights} follow the proof in Lean, with these differences.
The offsets in Lean are a random permutation, and the signs $\sigma_i$ in Lemma~\ref{cross} are put into the variables and not into the
bits. Lemma~\ref{top} and Proposition~\ref{fibres} are proved for every map from star diagrams to a set for which the conclusion of
Theorem~\ref{kontsevich} holds. They are then applied to the types of knots, where two types are identified if all invariants of finite
type up to a given order agree on them. Explicit estimates for
$1-1/(4(n+1)^2)\le a<1$ show that two strands of $\rho_a$ cross exactly once; the text counts zeros instead. In the two theorems the
constants exist, without explicit values. Smaller differences are listed in the archive.

\medskip\noindent\textbf{On paper only.} The remark after Theorem~\ref{types} about knots without orientation and about mirror images,
Corollary~\ref{cor}, the numerical values of the constants and Section~\ref{limits} are not formalized. The archive also contains two
programs that no proof uses. One checks the values of the constants, the counts in the proof of Corollary~\ref{cor} for $r\le300$, and
the elementary inequalities in the proof of Proposition~\ref{ceiling} at sample values. The other compares Lemmas~\ref{cross}
to~\ref{fibre} with the coefficients of $h^2$ and $h^3$ in Jones polynomials at $t=e^h$, modulo the prime $2^{61}-1$. It does so for $60$
random choices of letters and offsets with seven strands and all $2^7$ values of the bits.

\sect{Origin and use of AI}

The question is due to Even-Zohar, Hass, Linial and Nowik \cite{petal}. Mohan Kolli directed the work. OpenAI's Codex found
the method and a first proof of Theorem~\ref{main}, with weight systems from the Lie algebras $\mathfrak{gl}_r$, and the limit in
Section~\ref{limits} for these weight systems. Anthropic's Claude added Theorem~\ref{types} and Corollary~\ref{cor}. It then found the
simpler proof that is given here, and it wrote the Lean proof, the programs and the text. No specialist has read the paper, and no person
has checked the proofs.

\end{document}